\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\T}{\mathcal T}
\newcommand{\Lrank}{\mathcal L}
\newcommand{\AJR}{\operatorname{AJR}}
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\usepackage[a4paper,left=2.5cm,right=2.5cm,top=2.5cm,bottom=2.5cm,includeheadfoot]{geometry}
\title{Atomic size and weighted Sperner theory in the partition lattice}
\author{Giovanni Rossi\thanks{This research combines AI-assisted mathematical exploration with exact arithmetic and reproducible computational verification. The accompanying computational supplement is available at DOI \texttt{10.5281/zenodo.25563395}.}\\ Independent researcher\thanks{\texttt{roxyjean@gmail.com} ; ORCID 0000-0001-5215-4325}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Symmetric weights on the lattice of set partitions depend on block cardinalities rather than on the identities of the labels. We establish an exact reduction of the heaviest-antichain problem to a poset of integer partitions ordered by part merging, with orbit multiplicities included in the objective. Atomic size, the number of atoms below a partition, distinguishes elements of the same ordinary rank. We develop its M\"obius-theoretic interpretation, atomic join redundancy, rank-conditioned enumeration and the geometry of the associated size spectra. For the size-power family $w_\beta(P)=s(P)^\beta$ on partitions of positive rank, we study the weighted Sperner defect and the rank variance of heaviest antichains. Uniformly on bounded intervals of real exponents, the ratio of maximum antichain weight to maximum rank weight is asymptotic to the classical ratio of width to largest rank cardinality. Consequently weighted bending is eventually necessary and diverges, even for exponents rewarding large atomic size. On the inverse-power branch we distinguish the atomic takeover of the rank envelope from unrestricted atomic optimality, obtain their common three-term asymptotic expansion and show that the difference of the two exponents is eventually less than one. A cumulative cross-product condition gives a sufficient criterion for strong monotone rank displacement, despite the failure of likelihood-ratio ordering. We distinguish weighted Sperner restoration from a signed fixed-cardinality benchmark for the ordinary Canfield number. The intervening regime and the quantitative rank geometry of heaviest antichains remain open directions.
\end{abstract}


\section{Introduction}
The heaviest-antichain problem on a finite poset replaces cardinality by a sum of individual weights. On the partition lattice $\Pi_n$ the ordinary width eventually exceeds the largest rank cardinality, as established by Canfield \cite{C78}; the classical asymptotic theory of Canfield and Harper \cite{CH,C98} quantifies this difference. The weighted problem asks how a change of objective affects the location, weight and rank structure of an optimum. In particular, even if a largest antichain must occupy more than one ordinary rank, a heaviest antichain for another weight may be a complete rank.

Throughout we consider symmetric weights: partitions of the same type receive the same weight. The type coordinates are integer partitions, ordered here by part merging, not dominance. Their multiplicities retain the exact labelled objective. We first use the Boolean subset lattice as an elementary reference case for the weighted Sperner theorem. We then pass to the atomic-coordinate representation of the partition lattice and its clique partitioning polytope. The distinction between ordinary rank and the number of atoms below an element, or atomic size, is fundamental to the remainder of the paper. We follow the size function used in \cite{Rossi2011,Rossi2015}.

The main family is $s(P)^\beta$, with a signed exponent $\beta$. The ordinary cardinality problem is its central point $\beta=0$. Negative exponents penalize size, positive exponents reward it. To present the inverse-power estimates we write $t=-\beta\ge0$, reserving the signed parameter $\beta$ for the whole family. We distinguish the maximum weight from the full-rank envelope, and the equality of those values from rigidity of all optima. These distinctions also separate the ordinary Canfield number from the exponent at which weighted Sperner equality is first restored.

Sections 2--4 establish the symmetric reduction, atomic geometry and exact rank-conditioned size laws. Section 5 introduces weighted bending and finite comparison principles. Section 6 proves asymptotic transfer on compact signed-exponent intervals. Sections 7--8 concern atomic takeover and rank displacement on the inverse-power branch. Section 9 treats restoration thresholds and a fixed-benchmark signed exponent. The results are independent of any stronger dispersion estimate for unweighted largest antichains.

\section{Symmetric weights: from subsets to partition types}
\subsection{The Boolean lattice: a hypercube model}\label{subsec:boolean}
Before specializing to set partitions, consider the Boolean lattice
$2^{[n]}$, ordered by inclusion. The natural action of the symmetric group $\mathfrak S_n$
on the subsets of $[n]$ has exactly one orbit for each cardinality. Hence a
nonnegative symmetric weight on $2^{[n]}$ has the form
$w(A)=\omega(|A|)$, with $\omega:\{0,\ldots,n\}\to[0,\infty)$.
The weight of a complete orbit is $\binom nj\omega(j)$. Here the orbit
poset is simply the chain $0<1<\cdots<n$.

The characteristic-vector representation
\[
 A\longmapsto x_A=(\mathbf1_{\{i\in A\}})_{i=1}^n
 \in\{0,1\}^n\subset[0,1]^n
\]
is an order isomorphism onto the vertices of the unit hypercube with
coordinatewise order. The ordinary rank is the restriction of the
linear functional $x\mapsto\sum_i x_i$. Thus the level
$\binom{[n]}{j}=\{A\subseteq[n]:|A|=j\}$ consists of the cube vertices on the
hyperplane $\sum_i x_i=j$. Its convex hull is the hypersimplex
\[
 \operatorname{conv}\{x_A:|A|=j\}
 =\{x\in[0,1]^n:\textstyle\sum_i x_i=j\}.
\]
Indeed a vertex of the slice cannot have two fractional coordinates,
since opposite small changes in those coordinates would give a
nontrivial line segment in the slice. Nor can it have exactly one
fractional coordinate, since the sum is integral. Each slice is an
antichain even for the coordinatewise order on the continuous cube:
strict coordinatewise increase implies a strict increase of the sum.
The atoms of $2^{[n]}$ are the singleton sets. Every set is their
unique join over its members, and atomic size equals ordinary rank.

\begin{theorem}[Symmetric weighted Sperner theorem for the Boolean lattice]\label{thm:boolean}
For every nonnegative symmetric weight on $2^{[n]}$,
\begin{equation}\label{eq:booleanwidth}
 H_n^{\mathrm B}(w):=\max_{\mathcal A\text{ antichain in }2^{[n]}}
 \sum_{A\in\mathcal A}w(A)
 =\max_{0\le j\le n}\binom nj\omega(j).
\end{equation}
If this common optimum is positive, every heaviest antichain is a
complete cardinality level of maximum weight.
\end{theorem}
\begin{proof}
Choose a uniformly random permutation of $[n]$ and form its maximal
chain of initial segments. The probability that the chain meets a
particular $j$-set is $1/\binom nj$. Since a chain meets an antichain at
most once, the Lubell--Yamamoto--Meshalkin (LYM) inequality
\cite{Lubell1966,Yamamoto1954,Meshalkin1963}
follows:
\[
 \sum_{A\in\mathcal A}\binom n{|A|}^{-1}\le1.
\]
This inequality also follows from the more general set-pairs inequality
of Bollob\'as \cite{Bollobas1965}.
With $M=\max_j\binom nj\omega(j)$, the weight of $\mathcal A$ is at most
\[
 \sum_{j=0}^n \binom nj\omega(j)
 \frac{|\mathcal A\cap\binom{[n]}{j}|}{\binom nj}
 \le M\sum_{A\in\mathcal A}\binom n{|A|}^{-1}\le M.
\]
A complete maximizing level attains $M$.

If $M>0$ and the weight is $M$, equality holds in the LYM inequality,
so every maximal chain meets the antichain. Suppose an occupied level
$j$ is not full. The graph of $j$-sets joined by single-element
exchanges is connected, so there are adjacent $j$-sets $A,A'$ with
$A\in\mathcal A$ and $A'\notin\mathcal A$. Two maximal chains can be
chosen to differ only at this level, passing respectively through
$A$ and $A'$: use common initial segments up to $A\cap A'$, then the
two possible intermediate sets, then common segments from $A\cup A'$.
All shared members are comparable with $A$ and different from $A$,
so none belongs to $\mathcal A$. The chain through $A'$ then misses
$\mathcal A$, a contradiction. The occupied level is therefore full;
no element in any other level can be incomparable with all its members.
This proves rigidity. If $M=0$, all weights are zero and no rigidity
claim is made.
\end{proof}

\paragraph{The inverse-power family.}
For $n\ge2$, remove the empty set and specialize to
\[
 w^{\mathrm B}_{-t}(A)=|A|^{-t}=\exp(-t\log |A|),\qquad t\ge0.
\]
The same theorem applies by extending the weight to the empty set by
zero. The complete level weights and optimum are
\[
 L_{n,j}^{\mathrm B}(t)=\binom nj j^{-t},\qquad
 H_n^{\mathrm B}(t)=\max_{1\le j\le n}L_{n,j}^{\mathrm B}(t).
\]
At $t=0$ this is Sperner's theorem \cite{Sperner1928}. For $1\le i<j\le n$,
\[
 \frac{L_{n,j}^{\mathrm B}(t)}{L_{n,i}^{\mathrm B}(t)}
 =\frac{\binom nj}{\binom ni}\left(\frac{i}{j}\right)^t,
\]
which is strictly decreasing in $t$. Thus, writing
$J_n^{\mathrm B}(t)=\arg\max_j L_{n,j}^{\mathrm B}(t)$,
\[
 t_1<t_2\quad\Longrightarrow\quad
 \max J_n^{\mathrm B}(t_2)\le\min J_n^{\mathrm B}(t_1).
\]
Indeed a higher rank cannot become optimal at a later exponent if a
lower rank was already optimal at an earlier exponent. The comparison
also identifies the first exponent at which the singleton level is
optimal:
\[
 b_n^{\mathrm B}=\max\left\{0,
 \max_{2\le j\le n}\frac{\log(\binom nj/n)}{\log j}\right\}.
\]
The singleton level is uniquely optimal for $t>b_n^{\mathrm B}$;
optimality at the threshold need not be unique. This elementary model
separates weighted Sperner equality (valid for every symmetric weight)
from rank displacement and eventual atomic optimality (properties of
the inverse-power family).

\paragraph{Signed exponents and rank displacement.}
More generally, consider the signed power family
$w_\beta^{\mathrm B}(A)=|A|^\beta$, $\beta\in\mathbb R$,
on the nonempty subsets of $[n]$. The maximizing ranks are given by
\[
K_n^{\mathrm B}(\beta)
=\operatorname*{arg\,max}_{1\le j\le n}
\binom nj j^\beta.
\]
In particular, $K_n^{\mathrm B}(-t)=J_n^{\mathrm B}(t)$ for $t\ge0$.
Taking logarithms reduces the determination of the maximizing ranks
to the upper envelope of the affine functions
\[
\ell_{n,j}(\beta)=\log\binom nj+\beta\log j,
\qquad 1\le j\le n.
\]
Their slopes are strictly increasing in $j$, so the maximizing rank
is nondecreasing with $\beta$. A transition between two ranks $i<j$
can occur only at the crossing exponent
\[
\beta_{n;i,j}^{\mathrm B}
=\frac{\log\binom ni-\log\binom nj}{\log(j/i)}.
\]
Such a crossing produces a transition precisely when it lies on the
upper envelope.

\begin{figure}[!htb]
	\centering
	\includegraphics[width=0.68\textwidth,height=0.32\textheight,keepaspectratio]{3D-PlotBooleanLattice.png}
	\caption{Rank displacement in the Boolean lattice under the symmetric
		power weights $w_\beta^{\mathrm B}(A)=|A|^\beta$, with the empty set
		excluded. The horizontal axes represent the ground-set cardinality
		$2\le n\le50$ and the exponent $-20\le\beta\le20$, while the vertical
		axis and colour scale indicate the maximizing cardinality level $j$.
		Each horizontal segment represents an interval of exponents over
		which the same rank maximizes $\binom nj j^\beta$.
		Segment endpoints are determined by the crossings on the upper
		envelope of the logarithmic level weights, without interpolation
		between integer ranks or ground-set cardinalities.}
	\label{fig:boolean-rank-displacement}
\end{figure}

Figure~\ref{fig:boolean-rank-displacement} displays the resulting
rank profiles for a range of ground-set cardinalities and signed
exponents. At $\beta=0$, the maximizing levels are the classical
Sperner middle levels. Negative exponents favour lower ranks,
eventually producing the plateau $j=1$ associated with atomic
optimality. The transition to this plateau may skip several
intermediate ranks, whereas on the positive-exponent side the
displayed profiles exhibit a more gradual upward displacement.
For each fixed $n$, sufficiently large positive exponents
eventually make the top level uniquely optimal.

Despite these changes in the location of the optimum, every
heaviest antichain in this family remains a complete cardinality
level by Theorem~\ref{thm:boolean}. Thus even substantial rank
displacement can occur without any weighted Sperner defect.
The Boolean lattice provides a reference model against which the
weighted behaviour of the partition lattice can be compared:
the location of the optimum may change, but its level structure
is preserved.

\subsection{The Boolean lattice of atomic subsets}\label{subsec:closure}
We now distinguish the Boolean lattice on $[n]$, used as a model in
Subsection~\ref{subsec:boolean}, from the Boolean lattice on the atoms of
$\Pi_n$. Let $n\ge2$, let $E=\binom{[n]}2$ be the edge set of the complete
graph $K_n$, and put $N=|E|=\binom n2$. The ambient Boolean lattice is
$2^E\cong2^{[N]}$, with its $N+1$ cardinality levels.

Let $\Pi_n$ denote the lattice of partitions of $[n]$, ordered by refinement
(finer partitions lie below coarser ones in the Hasse diagram). For $F\subseteq E$, let $P_F$ be the
partition into connected components of the graph $([n],F)$, including its
isolated vertices. For a partition $P$ put
\[
 E(P)=\bigcup_{B\in P}\binom B2.
\]
Each pair in $E(P)$ corresponds to an atom below $P$. The closure
operator on the Boolean lattice is
\begin{equation}\label{eq:graphclosure}
 \operatorname{cl}(F)=E(P_F).
\end{equation}
It completes every connected component to a clique.

This is precisely the closure operator of the graphic matroid of the
complete graph $K_n$. The following classical representation of the
partition lattice as a lattice of flats (see \cite{Aigner1997}) is
recalled for completeness.

\begin{proposition}[The partition lattice as a closure system]\label{prop:closure}
The map $F\mapsto\operatorname{cl}(F)$ is extensive, order-preserving
and idempotent. Its fixed points, ordered by inclusion, are isomorphic
to $\Pi_n$ under $P\mapsto E(P)$. More precisely,
\[
 P_F\le P\quad\Longleftrightarrow\quad F\subseteq E(P).
\]
Under the embedding, meets are intersections and joins are closures
of unions. The map $F\mapsto P_F$ is surjective and preserves joins,
but need not preserve meets.
\end{proposition}
\begin{proof}
Every edge of $F$ lies in one of its components; adding edges within
components does not change those components. Inclusion of edge sets
can only unite components, proving the closure axioms. The displayed
equivalence follows since an edge set is contained in $E(P)$ exactly
when no edge connects different blocks of $P$. It also shows that
$E(P)$ is the least closed edge set containing any $F$ with $P_F=P$.
Taking $F=E(P)$ proves surjectivity. Intersections of closed edge sets
are closed, and the least closed superset of a union is its closure.
Finally, the connected components of $F\cup F'$ are exactly the
blocks of $P_F\vee P_{F'}$, giving join preservation. For a failure of
meet preservation when $n\ge3$, two distinct spanning trees on three
vertices can have intersection consisting of just one edge, although
their component partitions coincide.
\end{proof}

The Boolean lattice has an independent coordinate for every atom,
whereas the partition lattice requires transitive consistency among
those coordinates. The closure operation is a combinatorial retraction
onto the closed vertices, not a linear map on the ambient real cube.
This distinction will be important when comparing the two geometries.

\subsection{The clique partitioning polytope}\label{subsec:polytope}
In the characteristic-vector representation, put $x(P)=\mathbf1_{E(P)}$.
The convex hull
\begin{equation}\label{eq:partition-polytope}
 \mathcal P_n=\operatorname{conv}\{x(P):P\in\Pi_n\}\subseteq[0,1]^N
\end{equation}
is the clique partitioning polytope of $K_n$ (see
\cite{GW1989,GW1990}). We use the convention that a coordinate is one
when its endpoints belong to the same block. In this convention the
binary vertices are precisely the solutions of the transitivity
inequalities
\begin{equation}\label{eq:triangle}
 x_{uv}+x_{vw}-x_{uw}\le1
 \qquad(u,v,w\text{ distinct}),
\end{equation}
where $x_{uv}=x_{vu}$. Indeed these inequalities are equivalent on
binary vectors to transitivity of the relation defined by the ones;
adding reflexivity gives an equivalence relation. The inequalities
are valid on the whole convex hull. We do not identify their real
solution set in the unit cube with the convex hull: a complete
facial description is not required for our purposes.

\begin{proposition}[Full dimension and vertex contraction]\label{prop:vertex-contraction}
The polytope $\mathcal P_n$ is full-dimensional in $\mathbb R^N$.
For $n\ge3$ it is a proper subpolytope of $[0,1]^N$. Its vertices are
exactly the $B_n=|\Pi_n|$ vectors $x(P)$, where $B_n$ denotes the $n$-th Bell number, and
\[
 \frac{B_n}{2^N}=\exp\left(-\frac{\log2}{2}n^2+O(n\log n)\right).
\]
\end{proposition}
\begin{proof}
The finest partition and the $N$ atoms give the zero vector and all
standard basis vectors, which are affinely independent. Every binary
cube vertex is extreme in the cube, so remains extreme in any convex
subset containing it. Conversely every vertex of a convex hull of a
finite set belongs to that set. A vector having ones at $uv,vw$ and
zero at $uw$ violates \eqref{eq:triangle}, proving proper inclusion.
Finally $1\le B_n\le n^n$: for the upper bound encode a partition by
the function sending each label to the least label in its block.
Taking logarithms of $B_n/2^N$ gives the estimate.
\end{proof}

Proper inclusion here does not mean containment in the open interior
of the cube. Many boundary vertices remain, including the zero and
all-ones vectors. Nor does the reduction in the number of vertices
imply a reduction of affine dimension. In fact there is a direct
volume estimate, based on the smallest non-Boolean partition lattice.

\begin{proposition}[Volume contraction by Diamond constraints]\label{prop:volume}
With $N$-dimensional Lebesgue volume normalized so that $[0,1]^N$
has volume one,
\begin{equation}\label{eq:volume}
 \operatorname{Vol}_N(\mathcal P_n)\le 2^{-\lfloor n/3\rfloor^2}.
\end{equation}
\end{proposition}
\begin{proof}
On any three labels the admissible binary vectors, in the three edge
coordinates, are $000,100,010,001,111$. Let $e_1,e_2,e_3$ be the
three coordinate unit vectors in $\mathbb R^3$, let $o=(0,0,0)$ and
let $v=(1,1,1)$. Their convex hull, denoted by $D$, is a triangular
bipyramid with common triangular base $\operatorname{conv}\{e_1,e_2,e_3\}$
and apices $o$ and $v$. Indeed, the base lies in the plane
$x_1+x_2+x_3=1$, and the segment joining the two apices intersects
the base at its barycenter $(1/3,1/3,1/3)$. Thus the bipyramid is
the union of the two tetrahedra
\[
 T_o=\operatorname{conv}\{o,e_1,e_2,e_3\},
 \qquad
 T_v=\operatorname{conv}\{v,e_1,e_2,e_3\}.
\]
Their interiors are disjoint.

The volume of a tetrahedron with vertices $p_0,p_1,p_2,p_3$ is
one sixth of the volume of the parallelepiped spanned by the three
vectors issuing from $p_0$. Equivalently, it is
\[
 \frac{1}{3!}\left|\det(p_1-p_0,p_2-p_0,p_3-p_0)\right|.
\]
For $T_o$ take $p_0=o$. The three edge vectors are the unit vectors,
so
\[
 \operatorname{Vol}_3(T_o)
 =\frac{1}{6}\left|\det
 \begin{pmatrix}1&0&0\\0&1&0\\0&0&1\end{pmatrix}\right|
 =\frac{1}{6}.
\]
For $T_v$ take $p_0=v$. The three edge vectors are
$(0,-1,-1)$, $(-1,0,-1)$ and $(-1,-1,0)$, respectively. Hence
\[
 \operatorname{Vol}_3(T_v)
 =\frac{1}{6}\left|\det
 \begin{pmatrix}0&-1&-1\\-1&0&-1\\-1&-1&0\end{pmatrix}\right|
 =\frac{|-2|}{6}=\frac{1}{3}.
\]
Expanding the second determinant along its first row gives
$0-(-1)(-1)+(-1)(1)=-2$.
As the common triangular base has zero three-dimensional volume,
\[
 \operatorname{Vol}_3(D)=\frac{1}{6}+\frac{1}{3}=\frac{1}{2}.
\]
Thus $D$ occupies half the ordinary unit cube $[0,1]^3$. The
coordinate projection of $\mathcal P_n$ onto the three edge coordinates
of any three labels lies in $D$: each vertex of $\mathcal P_n$ projects
to one of the five admissible binary vectors, and coordinate projection
preserves convex combinations. The five vertices with the coordinatewise
order form the Diamond lattice $\Pi_3$.

We now select many triangles in $K_n$ whose edge coordinates are
pairwise disjoint. Let $m=\lfloor n/3\rfloor$. For $m\ge1$, we have
$3m\le n$, so we may choose three disjoint sets of $m$ labels each,
denoted by
\[
 A=\{a_0,\ldots,a_{m-1}\},\quad
 B=\{b_0,\ldots,b_{m-1}\},\quad
 C=\{c_0,\ldots,c_{m-1}\}.
\]
For instance, take $a_i=i+1$, $b_i=m+i+1$ and $c_i=2m+i+1$
for $0\le i<m$. Any labels beyond the first $3m$ are left unused
in this construction. For each of the $m^2$ choices of a pair of
indices $(i,j)$, select the triangle with vertices
\[
 (a_i,b_j,c_{(i+j)\bmod m}).
\]
Here $(i+j)\bmod m$ is the remainder when $i+j$ is divided by $m$,
so the third index is always in $\{0,\ldots,m-1\}$.

\emph{Example ($n=4$).}
Here $N=6$ and $m=1$. Take $A=\{1\}$, $B=\{2\}$ and $C=\{3\}$,
so $a_0=1$, $b_0=2$ and $c_0=3$. The only index pair is
$(0,0)$ and the resulting triangle is $(1,2,3)$. Its three edge
coordinates are those for $\{1,2\}$, $\{1,3\}$ and $\{2,3\}$.
The three remaining coordinates correspond to $\{1,4\}$, $\{2,4\}$
and $\{3,4\}$. If we impose only the constraints associated with
the selected triangle, the admissible region, up to reordering the
coordinates, is $D\times[0,1]^3$. Its six-dimensional volume is
$1/2$. This region contains $\mathcal P_4$; the constraints involving
label $4$ can only restrict the region further.

\emph{Example ($n=6$).}
Here $m=2$, and the first case with nontrivial residue arithmetic
is obtained by taking $A=\{1,2\}$, $B=\{3,4\}$ and $C=\{5,6\}$.
The index pairs $(0,0)$, $(0,1)$, $(1,0)$ and $(1,1)$ produce
the four triangles
\[
 (1,3,5),\quad(1,4,6),\quad(2,3,6),\quad(2,4,5).
\]
In particular, the last triangle uses $c_0=5$ because the remainder
of $1+1$ modulo $2$ is zero. No edge belongs to two of these
triangles, even though some of their vertices are shared.

In general, any edge between two of the three sets can belong to
at most one selected triangle. An edge $\{a_i,b_j\}$ determines
both indices directly. An edge $\{a_i,c_k\}$ determines $j$ as
the unique residue congruent to $k-i$ modulo $m$. Similarly, an
edge $\{b_j,c_k\}$ determines $i$ as the unique residue congruent
to $k-j$ modulo $m$. Hence the $m^2$ triangles are pairwise
edge-disjoint.

Consequently, the $m^2$ triangle restrictions involve disjoint
triples of coordinates of the ambient hypercube $[0,1]^N$.
After a permutation of the coordinates, the region obtained by
imposing just these restrictions is the Cartesian product of
$m^2$ copies of $D$ and the unrestricted factor
$[0,1]^{N-3m^2}$ on the remaining coordinates. It contains
$\mathcal P_n$ because every triangle restriction holds throughout
$\mathcal P_n$. By the product formula for Lebesgue volume,
\[
 \operatorname{Vol}_N(\mathcal P_n)
 \le \left(\frac12\right)^{m^2}\cdot 1
 =2^{-m^2}.
\]
This proves the claimed bound. If $m=0$, the bound is simply
$\operatorname{Vol}_N(\mathcal P_n)\le1$, which follows from
$\mathcal P_n\subseteq[0,1]^N$.
\end{proof}

Atomic size is the restriction to these vertices of the linear
functional $x\mapsto\sum_{e\in E}x_e$. Ordinary rank instead counts
the number of independent edges needed to generate the partition.
Equivalently, on the vertices $x(P)$ the graph Laplacian of the
associated union of cliques has rank $n-|P|$. To see this, its kernel
consists of vectors constant on each connected component, since its
quadratic form is the sum of squared differences over the edges.
The difference between the coordinate sum and this matrix rank is
precisely the redundancy developed in Section~\ref{sec:geometry}.
For our problem the order is coordinatewise order on the vertices,
not the facial inclusion order of the polytope.

\subsection{Set partitions and integer partitions}
We retain the refinement order on $\Pi_n$ introduced in Subsection~\ref{subsec:closure}. Thus $P\le Q$ if each block of $P$ is contained in a block of $Q$. The bottom element is the finest partition and the top is the one-block partition. Write $|P|$ for the number of blocks and $r(P)=n-|P|$ for the ordinary rank. The rank-$j$ level is denoted by $\Lrank_{n,j}=\{P:r(P)=j\}$, and has cardinality $S(n,n-j)$, where $S(n,k)$ is a Stirling number of the second kind.

Let $\T_n$ denote the set of integer partitions of $n$. The
\emph{type} of $P\in\Pi_n$ is the integer partition
$\lambda(P)\vdash n$ obtained by listing its block cardinalities in
weakly decreasing order. We formally define the \emph{type map} by
\[
 \lambda:\Pi_n\longrightarrow\T_n,
 \qquad P\longmapsto\lambda(P).
\]
This map is surjective: for any integer partition of $n$, one can
divide the $n$ labels into blocks having the prescribed cardinalities.
We use both the part notation and the multiplicity notation
\[
 \begin{gathered}
 \lambda=(\lambda_1,\ldots,\lambda_k)=1^{m_1}2^{m_2}\cdots n^{m_n},\\
 \sum_{a=1}^n a m_a=n,\qquad \ell(\lambda)=\sum_{a=1}^n m_a=k.
 \end{gathered}
\]
Here $\ell(\lambda)$ denotes the number of parts.
For each fixed integer partition $\lambda\in\T_n$, define
\[
 \mathcal O_\lambda=\{P\in\Pi_n:\lambda(P)=\lambda\}.
\]
This is the \emph{type class} of $\lambda$, namely the fiber of the
type map over $\lambda$: it consists of all labelled set partitions
with exactly those block cardinalities. The letter $\mathcal O$
anticipates its interpretation as an orbit under the action of
the symmetric group, established in Proposition~\ref{prop:orbit}.
For instance, when $n=4$ and $\lambda=(2,2)$,
\[
 \mathcal O_{(2,2)}=\{12|34,13|24,14|23\},
\]
where vertical bars separate the blocks. The three set partitions
are distinct but have the same type.

\begin{proposition}[Type multiplicity]\label{prop:orbit}
The type classes are precisely the orbits of the natural action of the symmetric group $\mathfrak S_n$ on $\Pi_n$. Their cardinalities are
\begin{equation}\label{eq:multiplicity}
 N_\lambda=|\mathcal O_\lambda|=\frac{n!}{\prod_{a=1}^n(a!)^{m_a}m_a!}.
\end{equation}
\end{proposition}
\begin{proof}
Relabelling preserves the block cardinalities. Conversely, for partitions of the same type, match their blocks of each cardinality and choose a bijection between every pair of matched blocks. The combined bijection is a permutation of $[n]$. The stabilizer of a partition consists of permutations within its blocks and permutations exchanging blocks of equal cardinality. Its order is $\prod_a(a!)^{m_a}m_a!$, giving \eqref{eq:multiplicity} by the orbit--stabilizer formula.
For the classical enumeration of set partitions of a prescribed type,
see also \cite[Theorem~5.22]{Bona2006}.
\end{proof}

\begin{definition}[Symmetric weights]\label{def:sym}
A function $w:\Pi_n\to[0,\infty)$ is \emph{symmetric} if
\[
 \lambda(P)=\lambda(Q)\quad\Longrightarrow\quad w(P)=w(Q).
\]
Equivalently, $w(\sigma P)=w(P)$ for every $P\in\Pi_n$ and $\sigma\in\mathfrak S_n$.
\end{definition}
Thus a symmetric weight factors uniquely through the type map: there is a function $\omega$ on the integer partitions of $n$ such that $w(P)=\omega(\lambda(P))$. The total weight of the type class is
\begin{equation}\label{eq:typeweight}
 W_\lambda=N_\lambda\omega(\lambda).
\end{equation}
The distinction between the individual weight $\omega(\lambda)$ and the class weight $W_\lambda$ is essential. Integer partitions are not given equal multiplicity: indeed
\[
 \sum_{\lambda\vdash n}N_\lambda=|\Pi_n|,
 \qquad \sum_{\substack{\lambda\vdash n\\\ell(\lambda)=k}}N_\lambda=S(n,k).
\]

\subsection{The refinement order on integer partitions}
We now equip the set $\T_n$ of integer partitions of $n$ with the order given by part merging. In detail, $\lambda\preceq\mu$ if the parts of $\lambda$, with their multiplicities, can be grouped into nonempty groups whose sums are the parts of $\mu$. Write $\lambda\prec\mu$ for strict inequality in this order. This is the refinement order, not the dominance order. It is reflexive and transitive by grouping; antisymmetry follows because a nontrivial merger strictly reduces the number of parts. Its rank is $r(\lambda)=n-\ell(\lambda)$: each cover merges exactly two parts, since a grouping involving more than one binary merger admits an intermediate type.

A chain in $\T_n$ is called a \emph{type chain}, and an
antichain in $\T_n$ is called a \emph{type antichain}.
Thus a type chain is a sequence of integer partitions
\[
\lambda^{(1)}\prec\lambda^{(2)}\prec\cdots
\prec\lambda^{(m)},
\]
in which each successive type is obtained from the preceding
one by merging parts.

\begin{lemma}[Compatibility and chain lifting]\label{lem:lift}
The type map $\lambda:\Pi_n\to\T_n$ is order-preserving. For any $\lambda\preceq\mu$ and any $P\in\mathcal O_\lambda$ there exists $Q\in\mathcal O_\mu$ with $P\le Q$. Consequently every chain in $\T_n$ lifts to a chain in $\Pi_n$. Distinct comparable set partitions have distinct types.
\end{lemma}
\begin{proof}
Suppose $P\le Q$ in the refinement order of set partitions.
Each block of $Q$ is the union of one or more blocks of $P$, and
its cardinality is the sum of their cardinalities. Since the blocks
of $Q$ partition the underlying set, these unions give a grouping of
all parts of $\lambda(P)$ whose sums are precisely the parts of
$\lambda(Q)$. By definition of the order on $\T_n$, this proves
$\lambda(P)\preceq\lambda(Q)$, so the type map is order-preserving.

Conversely, suppose $\lambda\preceq\mu$ in $\T_n$.
Fix any $P\in\mathcal O_\lambda$, meaning that $P$ is a set
partition of type $\lambda$. Choose a grouping of the parts of
$\lambda$ whose sums, with multiplicities, are the parts of $\mu$.
Match each occurrence of a part of $\lambda$ to a distinct block
of $P$ of the corresponding cardinality. This is possible even
when some part sizes repeat, since $P$ has exactly the prescribed
multiplicities. For each group of parts take the union of the
corresponding blocks of $P$. The resulting unions are disjoint,
nonempty, and cover $[n]$, so they form a set partition $Q$.
Every block of $P$ belongs to one of these unions, giving $P\le Q$.
The block cardinalities of $Q$ are the group sums, so
$\lambda(Q)=\mu$, or equivalently $Q\in\mathcal O_\mu$.

For example, take $n=4$, $\lambda=(2,1,1)$, $\mu=(2,2)$,
and $P=13|2|4$. The grouping of the two parts of size one
into a part of size two corresponds to merging the two singleton
blocks of $P$. The resulting partition is $Q=13|24$, of type
$\mu$, and it lies above $P$ in the Hasse diagram.

For a chain of types $\lambda_1\prec\cdots\prec\lambda_t$,
start with any set partition $P_1$ of type $\lambda_1$.
Apply the preceding construction to $P_1$ and $\lambda_2$,
obtaining $P_2$ of type $\lambda_2$ with $P_1\le P_2$, and
continue in this way. At step $i$ we obtain $P_i$ of type
$\lambda_i$, and hence a chain lifting the prescribed chain
of types.

Finally, if $P<Q$, at least two blocks of $P$ must be united
in passing to $Q$, so $|P|>|Q|$. The numbers of parts of
$\lambda(P)$ and $\lambda(Q)$ are therefore different, which
proves that strictly comparable set partitions have different types.
In particular, each inequality in a lift of a strict type chain
is itself strict.
\end{proof}

If $\mathcal B$ is an antichain in $\T_n$, then the union of its complete type classes is an antichain in $\Pi_n$. The converse statement for an arbitrary labelled antichain need not hold. For example, in $\Pi_4$ the two partitions $12|34$ and $13|2|4$ are incomparable, but their types $(2,2)$ and $(2,1,1)$ are comparable. The exact reduction below is therefore not a consequence of simply projecting arbitrary antichains to their types.

\subsection{The heaviest-antichain problem}
For a symmetric nonnegative weight $w$ define
\begin{align}
 H_n(w)&=\max_{\mathcal A\text{ antichain in }\Pi_n}\sum_{P\in\mathcal A}w(P),\label{eq:width}\\
 R_n(w)&=\max_{0\le j<n}\sum_{P\in\Lrank_{n,j}}w(P).\label{eq:rankwidth}
\end{align}
We say that the weighted Sperner equality holds when $H_n(w)=R_n(w)$. In general $H_n(w)\ge R_n(w)$, since each rank is an antichain. We distinguish equality of the two optimal values from the stronger assertion that every optimum is a full rank. Zero-weight elements require separate care when discussing rigidity.

An antichain $\mathcal A\subseteq\Pi_n$ is called
\emph{symmetric} if $\sigma\mathcal A=\mathcal A$
for every $\sigma\in\mathfrak S_n$, where
$\sigma\mathcal A=\{\sigma P:P\in\mathcal A\}$.
Equivalently, a symmetric antichain is an antichain
consisting of complete type classes.

The classical orbit theorem of Kleitman, Edelberg and Lubell \cite{KEL1971} gives an unweighted optimum consisting of whole orbits. We state the weighted specialization and give the averaging and interval argument explicitly, since its preservation of the weighted rank distribution will also be used in Section~\ref{sec:bending}.
\begin{theorem}[Exact symmetric type reduction]\label{thm:reduction}
For any symmetric nonnegative weight on $\Pi_n$,
\begin{equation}\label{eq:reduction}
 \boxed{H_n(w)=\max_{\mathcal B\text{ antichain in }\T_n}
 \sum_{\lambda\in\mathcal B}W_\lambda.}
\end{equation}
In particular, there exists a heaviest antichain that is a union of complete type classes. The statement remains valid upon deleting the finest partition and its corresponding type.
\end{theorem}
\begin{proof}
The lifting of a type antichain gives the inequality from right to left in \eqref{eq:reduction}. To prove the reverse inequality, take a heaviest labelled antichain $\mathcal A$ and average its indicator under relabelling. The resulting function is constant on each type class, with value
\[
 x_\lambda=\frac{|\mathcal A\cap\mathcal O_\lambda|}{N_\lambda}.
\]
For any type chain $C$, choose a lifted chain in $\Pi_n$ by Lemma~\ref{lem:lift}. Every relabelling of that chain intersects $\mathcal A$ at most once. Averaging this inequality gives
\begin{equation}\label{eq:chainconstraint}
 x_\lambda\ge0,\qquad \sum_{\lambda\in C}x_\lambda\le1
 \quad\text{for every chain }C\text{ in }\T_n.
\end{equation}
The objective is unchanged:
\[
 \sum_{\lambda\vdash n}W_\lambda x_\lambda
 =\sum_{P\in\mathcal A}w(P)=H_n(w).
\]
For each type $\lambda$ let $h_\lambda$ be the maximum sum of $x$ over chains ending at $\lambda$. By \eqref{eq:chainconstraint}, $0\le h_\lambda-x_\lambda\le h_\lambda\le1$. If $\lambda\prec\mu$, appending $\mu$ to a maximizing chain ending at $\lambda$ shows that $h_\mu-x_\mu\ge h_\lambda$. Thus the intervals
\[
 I_\lambda=(h_\lambda-x_\lambda,h_\lambda]\subseteq[0,1]
\]
are disjoint for strictly comparable types. For $u\in[0,1]$ put $\mathcal B_u=\{\lambda:u\in I_\lambda\}$. This is an antichain, and integrating its weight yields
\[
 \int_0^1\sum_{\lambda\in\mathcal B_u}W_\lambda\,du
 =\sum_{\lambda\vdash n}W_\lambda x_\lambda=H_n(w).
\]
At least one $\mathcal B_u$ has weight at least $H_n(w)$, completing the proof. Deleting the bottom type does not affect the chain-lifting or interval argument on the remaining types.
\end{proof}

The theorem replaces an optimization over the Bell number $B_n=|\Pi_n|$ of set partitions by one over the integer-partition number $p(n)=|\T_n|$. The reduction is exact, with the orbit multiplicities incorporated into the new objective. No assertion is made that every optimal labelled antichain must be symmetric.

\begin{corollary}[A sufficient condition for uniqueness]\label{cor:unique}
If the weighted type poset has a unique heaviest antichain $\mathcal B$, then $\bigcup_{\lambda\in\mathcal B}\mathcal O_\lambda$ is the unique heaviest labelled antichain.
\end{corollary}
\begin{proof}
Apply the averaging and interval construction to any heaviest labelled antichain. Every resulting type antichain has weight at most the common optimum. Since their average weight equals it, almost every resulting type antichain is optimal and hence equals $\mathcal B$. The measure of the set of parameters selecting $\lambda$ is $x_\lambda$, so $x_\lambda=1$ for $\lambda\in\mathcal B$ and $0$ otherwise. This forces the labelled antichain to contain exactly the complete classes in $\mathcal B$.
\end{proof}

\subsection{Exact certificates on the type poset}
The interval argument is the usual chain-polytope integrality mechanism (cf. \cite{Stanley1986}). It applies to every vector satisfying \eqref{eq:chainconstraint}, not just averaged indicators. Hence the maximum in \eqref{eq:reduction} is also the optimum of the finite linear program
\[
 \max\left\{\sum_\lambda W_\lambda x_\lambda:
 x_\lambda\ge0,\ \sum_{\lambda\in C}x_\lambda\le1\text{ for every chain }C\right\}.
\]
Its dual gives a convenient certificate of global optimality.
\begin{corollary}[Chain-cover certificate]\label{cor:dual}
Let $\mathcal C$ consist of all nonempty chains in $\T_n$. Then
\[
 H_n(w)=\min\left\{\sum_{C\in\mathcal C}y_C:
 y_C\ge0,\ \sum_{C\ni\lambda}y_C\ge W_\lambda
 \text{ for each }\lambda\right\}.
\]
In particular, a type antichain and feasible chain-cover coefficients with equal primal and dual weights certify a global optimum in $\Pi_n$.
\end{corollary}
\begin{proof}
The asserted minimum is the dual of the displayed finite linear program. The primal is feasible and bounded by its singleton-chain constraints; the dual is feasible by assigning each singleton chain its class weight. Strong linear programming duality gives equality. Alternatively, the certificate inequality itself follows by summing the coverage constraints over an antichain, which meets every chain at most once.
\end{proof}

For symmetric weights the full-rank benchmark is similarly computed in type coordinates:
\begin{equation}\label{eq:ranktype}
 R_n(w)=\max_{0\le j<n}\sum_{\ell(\lambda)=n-j}W_\lambda.
\end{equation}
The difference between \eqref{eq:reduction} and \eqref{eq:ranktype} is the weighted Sperner defect. Thus the general problem is now formulated entirely in terms of integer partitions, their refinement relations and their weighted multiplicities.

\subsection{The atomic-size specialization}
For a set partition $P$, let $s(P)$ be the number of atoms below $P$. Since the atoms correspond to unordered pairs of elements, $s$ depends only on type and satisfies
\[
 r(\lambda)=n-\ell(\lambda),\qquad
 s(\lambda)=\sum_{a=1}^n m_a\binom a2.
\]
Our principal family of symmetric weights is
\begin{equation}\label{eq:power}
 w_\beta(P)=s(P)^\beta=\exp(\beta\log s(P)),\qquad \beta\in\mathbb R.
\end{equation}
Here and in subsequent sections concerning this family we omit the finest partition, whose size is zero. Denote the remaining poset by $\Pi_n^+$. At $\beta=0$ this omission does not change the ordinary width or the largest rank cardinality for $n\ge2$. On $\Pi_n^+$ the weight is strictly positive. Formula \eqref{eq:reduction} specializes to
\begin{equation}\label{eq:exptype}
 \boxed{W_\lambda(\beta)=\frac{n!}{\prod_a(a!)^{m_a}m_a!}
 \left(\sum_a m_a\binom a2\right)^\beta,\qquad \lambda\ne1^n.}
\end{equation}
For inverse powers, write $t=-\beta\ge0$, so $w_{-t}(P)=s(P)^{-t}$. This is an exponential family in logarithmic size, not the family $\exp(\beta s)$. The multiplicity factor in \eqref{eq:exptype} measures the number of labelled realizations of a type; the power factor weights its atomic geometry.

\section{Atomic size and atomic join redundancy}\label{sec:geometry}
\subsection{The M\"obius-theoretic definition of size}
The refinement order assigns the same rank increment to every merger, irrespective of the sizes of the two blocks being merged. To distinguish these mergers we use the atomic size function introduced in the study of partition distances \cite{Rossi2011,Rossi2015}. Its characterization by M\"obius inversion is particularly appropriate for symmetric weights.

Let $L$ be a finite lattice with bottom $0_L$, atom set $\operatorname{At}(L)$, and M\"obius function $\mu_L$. For a function $f:L\to\mathbb R$ write
\[
 \widehat f(x)=\sum_{y\le x}\mu_L(y,x)f(y),\qquad
 f(x)=\sum_{y\le x}\widehat f(y).
\]
For $x\in L$ let $A(x)=\{a\in\operatorname{At}(L):a\le x\}$. Define $s_L$ by the condition
\begin{equation}\label{eq:mobius-size}
 \widehat{s_L}=\mathbf1_{\operatorname{At}(L)}.
\end{equation}
By inversion, $s_L(x)=|A(x)|$. In particular, in $\Pi_n$ the atom corresponding to the pair $\{u,v\}$ lies below $P$ exactly when $u$ and $v$ belong to the same block of $P$. Thus
\begin{equation}\label{eq:size}
 \boxed{s(P)=\sum_{B\in P}\binom{|B|}{2}
 =\sum_{a=1}^n m_a\binom a2=s(\lambda(P)).}
\end{equation}
The atom-count formula therefore follows from the M\"obius-theoretic definition; it is not a separate choice of statistic.

\begin{proposition}[Invariant atom-supported functions]\label{prop:atom-invariance}
Let $G$ be a group of automorphisms of a finite lattice $L$. The space of $G$-invariant real functions whose M\"obius transforms are supported on atoms consists precisely of the functions
\[
 f(x)=\sum_{O\in\operatorname{At}(L)/G}c_O|A(x)\cap O|,
 \qquad c_O\in\mathbb R.
\]
The coefficients are unique. In particular, the symmetric functions on $\Pi_n$ with atom-supported M\"obius transforms form the one-dimensional space spanned by $s$.
\end{proposition}
\begin{proof}
The M\"obius function is invariant under automorphisms, as follows from its defining recursion. Hence $f$ is invariant if and only if $\widehat f$ is invariant. Under the support assumption, $\widehat f$ is determined by its constant value $c_O$ on each orbit of atoms, and inversion gives the formula. Conversely every such orbit sum has the required symmetry and transform. Evaluating at an atom recovers its coefficient. The action of $\mathfrak S_n$ on the atoms of $\Pi_n$ is transitive, proving the last assertion.
\end{proof}

In this precise sense, $s$ is canonical: it is the unique symmetric atom-supported function normalized to have value one on every atom. The inverse-power weights in \eqref{eq:power} are obtained by a nonlinear transformation of this distinguished symmetric statistic. The atom-support condition concerns the M\"obius transform of $s$ itself, not a condition imposed on the general symmetric weights of Definition~\ref{def:sym}.

\begin{proposition}[Atomic support and supermodularity]\label{prop:support}
In an atomistic lattice, the map $x\mapsto A(x)$ is an order embedding into the Boolean poset $2^{\operatorname{At}(L)}$. In particular, $s_L$ is strictly increasing on comparable distinct elements. In every finite lattice,
\[
 s_L(x\vee y)+s_L(x\wedge y)-s_L(x)-s_L(y)=|A(x\vee y)\setminus(A(x)\cup A(y))|\ge0.
\]
\end{proposition}
\begin{proof}
The forward order implication is immediate; the converse in an atomistic lattice follows from $x=\bigvee A(x)$. A strict inclusion of finite supports entails a strict increase in cardinality. By the definition of meet, an atom lies below $x\wedge y$ if and only if it lies below both $x$ and $y$. Thus
\[
 A(x\wedge y)=A(x)\cap A(y).
\]
Since both $x$ and $y$ lie below their join, we also have
\[
 A(x)\cup A(y)\subseteq A(x\vee y).
\]
By inclusion--exclusion,
\[
 |A(x)\cup A(y)|=s_L(x)+s_L(y)-s_L(x\wedge y).
\]
Consequently,
\[
 |A(x\vee y)\setminus(A(x)\cup A(y))|=s_L(x\vee y)-|A(x)\cup A(y)|.
\]
Substituting the preceding identity gives the claimed equality, whose right-hand side is nonnegative.
\end{proof}

For $\Pi_n$ the atomic-support embedding is exactly the closed-edge-set
representation of Subsection~\ref{subsec:closure}. By
\eqref{eq:partition-polytope} and \eqref{eq:triangle}, this represents
partitions as the vertices of a proper subpolytope of the ambient
Boolean cube when $n\ge3$. The coordinate sum is atomic size, which is
strictly order-preserving, so each size stratum is an antichain.
Nevertheless, size is not a grading, as the merger formula below shows.
Ordinary rank and atomic size must therefore remain distinct even when
both are expressed in the same type coordinates.

\subsection{Atomic join representations}
An \emph{atomic join representation} of a partition $P$ is a set $F$ of distinct atoms with $\bigvee F=P$. We allow the empty set for the finest partition. Identifying atoms with edges of the complete graph on $[n]$, such a representation is exactly a graph whose connected components are the blocks of $P$: connectivity describes the equivalence relation generated by the selected pairs.

\begin{theorem}[Cardinalities of atomic representations]\label{thm:representations}
For every $P\in\Pi_n$,
\[
 \min_{\bigvee F=P}|F|=r(P),\qquad
 \max_{\bigvee F=P}|F|=s(P).
\]
The maximum-cardinality representation is unique. The inclusion-minimal representations are precisely the spanning forests with one tree on each block; in particular they all have cardinality $r(P)$. Every integer between $r(P)$ and $s(P)$ occurs as the cardinality of a representation. The number of minimum-cardinality representations is
\begin{equation}\label{eq:trees}
 \tau(P)=\prod_{\substack{B\in P\\ |B|\ge2}}|B|^{|B|-2}
 =\prod_{a\ge2}a^{(a-2)m_a}.
\end{equation}
\end{theorem}
\begin{proof}
A connected graph on $a$ vertices has at least $a-1$ edges, and equality holds for a tree. The complete graph on those vertices has the largest possible number of edges. Summing over the blocks gives the extrema; a representation containing a cycle is not inclusion-minimal, since removing an edge of the cycle preserves connectivity. The full atomic support is the unique largest representation. Starting with any spanning forest and adjoining unused edges of the support one at a time gives every intermediate cardinality. Finally, Cayley's tree formula counts the trees on each labelled block, independently of the other blocks, giving \eqref{eq:trees}.
\end{proof}

\begin{definition}[Atomic join redundancy]\label{def:ajr}
The \emph{atomic join redundancy} of $P$ is the difference between the maximum and minimum cardinalities of its atomic join representations:
\begin{equation}\label{eq:ajr}
 \boxed{\AJR(P)=s(P)-r(P)=\sum_{a=1}^n m_a\binom{a-1}{2}.}
\end{equation}
\end{definition}
As usual $\binom{0}{2}=\binom{1}{2}=0$. This statistic also equals the dimension of the cycle space of the graph of all atoms below $P$: a graph with $n$ vertices, $s(P)$ edges and $|P|$ components has cycle-space dimension $s(P)-n+|P|$. Atomic join redundancy measures the excess cardinality of the available generating set, not the number $\tau(P)$ of minimal representations. These quantities encode different aspects of the same atomic geometry.

\begin{theorem}[Zero redundancy]\label{thm:zero}
For a partition $P$ the following conditions are equivalent:
\begin{enumerate}
 \item $\AJR(P)=0$;
 \item every block of $P$ has cardinality at most two;
 \item $P$ has a unique atomic join representation;
 \item the principal ideal $[\bot,P]$ is Boolean.
\end{enumerate}
Consequently, a rank-$j$ partition with zero redundancy exists if and only if $2j\le n$.
\end{theorem}
\begin{proof}
The first two conditions are equivalent by \eqref{eq:ajr}. If the first holds, the minimum and maximum representation cardinalities coincide; the unique maximum representation is then the only representation. If redundancy is positive, a spanning forest and the full atomic support are distinct representations. For the last equivalence, the principal ideal factors as $\prod_{B\in P}\Pi_{|B|}$. Factors on one or two elements are Boolean. A factor on at least three elements contains an interval isomorphic to $\Pi_3$, the five-element Diamond, which is not Boolean. Hence such a factor prevents the product from being Boolean. A partition into singletons and doubletons has rank equal to its number of doubletons, so it has rank $j$ exactly when its type is $2^j1^{n-2j}$, which exists precisely for $2j\le n$.
\end{proof}

If a cover $P\lessdot Q$ merges blocks of cardinalities $a,b$, then
\begin{equation}\label{eq:increments}
 \boxed{r(Q)-r(P)=1,\quad s(Q)-s(P)=ab,\quad
 \AJR(Q)-\AJR(P)=ab-1.}
\end{equation}
The size increment counts the newly created pairs joining the two blocks. Atomic join redundancy is therefore nondecreasing along refinement, and it is constant on a cover exactly when two singletons merge. Unlike size strata, redundancy strata need not be antichains.

\subsection{Extremal types at fixed rank}
Fix a block count $k$, put $j=n-k$, and write the Euclidean division
\[
 n=qk+b,\qquad 0\le b<k.
\]
Call a type \emph{equidistributed} if its parts differ by at most one. Call a type concentrated if it has at most one part greater than one.

\begin{theorem}[Extremal atomic size]\label{thm:extremal}
Among the partitions of $[n]$ into $k$ blocks the minimum and maximum atomic sizes are, respectively,
\begin{align}
 E(n,k)&=(k-b)\binom q2+b\binom{q+1}2,\label{eq:min-size}\\
 U(n,k)&=\binom{j+1}2.\label{eq:max-size}
\end{align}
The minimizing type is uniquely $((q+1)^b,q^{k-b})$, and the maximizing type is uniquely $(j+1,1^{k-1})$. At $j=0$ both denote the all-singleton type. The same extremizers minimize and maximize $\AJR$, since ordinary rank is fixed.
\end{theorem}
\begin{proof}
For two parts $a,c$ with $a\ge c+2$, the transfer $(a,c)\mapsto(a-1,c+1)$ decreases size by $a-c-1>0$. Repeated transfers must terminate at an equidistributed type, which is uniquely determined by $n,k$. Conversely, if $a\ge c\ge2$, the transfer $(a,c)\mapsto(a+1,c-1)$ increases size by $a-c+1>0$. Repeated transfers terminate at a type with at most one nonsingleton part, necessarily the indicated concentrated type. Evaluating \eqref{eq:size} at these two types proves the formulas.
\end{proof}

These transfer identities express strict Schur convexity of $s(\lambda)=(\sum_i\lambda_i^2-n)/2$ on distinct comparable types in the majorization order at fixed length. Here majorization is used only to compare block-size distributions, not as the refinement order of $\T_n$.

The extremal type multiplicities follow directly from Proposition~\ref{prop:orbit}. For $j\ge1$ they are
\[
 N_{\mathrm{eq}}=\frac{n!}{(q!)^{k-b}((q+1)!)^b(k-b)!b!},\qquad
 N_{\mathrm{conc}}=\binom n{j+1}.
\]
At rank zero both multiplicities are one. Extremizing individual atomic size does not necessarily extremize the total weight of a type class, since the multiplicities in \eqref{eq:exptype} also enter the objective.

\begin{proposition}[Modular elements and maximal redundancy]\label{prop:modular}
The modular elements of the geometric lattice $\Pi_n$ are precisely the partitions with at most one nonsingleton block. Consequently, at every ordinary rank the elements of maximal atomic join redundancy are precisely the modular elements of that rank.
\end{proposition}
\begin{proof}
Use the rank characterization of a modular element in a geometric lattice: $P$ is modular if and only if $r(P)+r(Q)=r(P\wedge Q)+r(P\vee Q)$ for every $Q$. Suppose first that $P$ has a single nonsingleton block $B$ of size $a$, intersecting $t$ blocks of $Q$. In the join precisely these $t$ blocks are united, so $r(P\vee Q)-r(Q)=t-1$. The meet splits $B$ into its $t$ nonempty intersections, so $r(P)-r(P\wedge Q)=t-1$. This gives the required identity. The finest partition also satisfies the identity. Conversely, if $P$ has two nonsingleton blocks, choose distinct $u,v$ in one and distinct $x,y$ in the other. Let $Q$ have doubletons $\{u,x\},\{v,y\}$ and all remaining elements singleton. Then $r(Q)=2$, $r(P\wedge Q)=0$, and $r(P\vee Q)=r(P)+1$, contradicting the rank identity. The last assertion now follows from Theorem~\ref{thm:extremal}.
\end{proof}

In particular, modularity does not signify economy of atomic representation. At fixed rank, modular elements have the greatest possible excess of available atoms over the minimum number needed to generate the partition.

\subsection{The hierarchy of unavoidable redundancy}
Theorem~\ref{thm:extremal} immediately gives the following formulas for the extremal redundancy at rank $j$:
\begin{align}
 A_{\min}(n,j)&=(k-b)\binom{q-1}{2}+b\binom q2,\label{eq:min-ajr}\\
 A_{\max}(n,j)&=\binom j2.\label{eq:max-ajr}
\end{align}

\begin{corollary}[Convex lower envelope]\label{cor:convex}
On the interval $(q-1)n/q\le j\le qn/(q+1)$, restricted to $0\le j\le n-1$, the minimum redundancy has the piecewise-linear extension
\begin{equation}\label{eq:piecewise}
 A_{\min}(n,j)=\frac{(q-1)(q+2)}2j-\frac{q(q-1)}2n.
\end{equation}
This extension is convex, with breakpoints $n/2,2n/3,3n/4,\ldots$ in the relevant range.
\end{corollary}
\begin{proof}
Substituting $b=n-qk$ and $k=n-j$ into \eqref{eq:min-ajr} gives \eqref{eq:piecewise}. The indicated interval is the closure of the range where $q=\lfloor n/k\rfloor$ (the formula at the right endpoint agrees with the next piece). Adjacent affine expressions agree at their common endpoint $qn/(q+1)$. Their slopes, $(q-1)(q+2)/2$, strictly increase with $q$. This proves convexity and the breakpoint assertion.
\end{proof}

The first three affine expressions are $0$, $2j-n$, and $5j-3n$. The initial zero interval agrees with Theorem~\ref{thm:zero}. Above $n/2$, positive redundancy becomes unavoidable, even at the most equidistributed type.

\begin{corollary}[Minimum size and weight contrast]\label{cor:contrast}
The minimum atomic size $E(n,n-j)$ strictly increases with $j$ on the integer ranks.
For $t>0$ and $1\le j\le n-1$, define the \emph{weight contrast}
within rank $j$ to be the ratio of the largest to the smallest
individual inverse-power weight $s(P)^{-t}$ in that rank.
Then
\[
 \frac{\max_{P\in\Lrank_{n,j}}s(P)^{-t}}{\min_{P\in\Lrank_{n,j}}s(P)^{-t}}
 =\left(\frac{\binom{j+1}2}{j+A_{\min}(n,j)}\right)^t.
\]
For $2j\le n$ this is $((j+1)/2)^t$.
\end{corollary}
\begin{proof}
Fix $0\le j<n-1$ and choose a partition $Q$ of rank $j+1$
that minimizes atomic size within its rank. Since $j+1>0$,
at least one block of $Q$ has cardinality greater than one.
Split such a block into two nonempty blocks of cardinalities $a,b$,
obtaining a partition $P$ of rank $j$. Reversing the cover operation
in \eqref{eq:increments} gives $s(Q)-s(P)=ab>0$.
Since the minimum size at rank $j$ cannot exceed $s(P)$, we have
\[
 E(n,n-j)\le s(P)<s(Q)=E(n,n-j-1).
\]
This proves the strict increase.

To evaluate the weight contrast, keep the rank $j$ fixed and
compare individual partitions in that rank, rather than total
weights of ranks or type classes. All atomic sizes at positive
rank are positive. As the function $s\mapsto s^{-t}$ is strictly
decreasing for $t>0$, the partitions of minimum atomic size
attain the largest individual weight, whereas the partitions
of maximum atomic size attain the smallest individual weight.
By Theorem~\ref{thm:extremal} and the definition of atomic join
redundancy, these two extremal sizes are
\[
 s_{\min}=E(n,n-j)=j+A_{\min}(n,j),
 \qquad s_{\max}=\binom{j+1}2.
\]
Consequently the largest and smallest weights are
$s_{\min}^{-t}$ and $s_{\max}^{-t}$, respectively. Their ratio is
\[
 \frac{s_{\min}^{-t}}{s_{\max}^{-t}}
 =\left(\frac{s_{\max}}{s_{\min}}\right)^t
 =\left(\frac{\binom{j+1}2}{j+A_{\min}(n,j)}\right)^t.
\]
If $2j\le n$, a partition into $j$ doubletons and $n-2j$
singletons has zero redundancy, so $A_{\min}(n,j)=0$.
The ratio then reduces to $((j+1)/2)^t$.
\end{proof}

The contrast is at least one, and equals one precisely when all
individual weights in the rank coincide. It measures the largest
multiplicative advantage of one partition over another in the same
rank, independently of how many partitions attain either extreme.
For example, at $n=4$ and $j=2$ the two types are $(2,2)$ and
$(3,1)$, with atomic sizes two and three, respectively.
The largest individual weight is $2^{-t}$, attained by each
partition of type $(2,2)$, and the smallest is $3^{-t}$,
attained by each partition of type $(3,1)$. Their contrast is
$(3/2)^t$; for $t=1$ the heaviest individual partitions in
that rank have weight $1/2$ and the lightest have weight $1/3$.

\subsection{Rank compression and closure multiplicity}\label{subsec:compression}
The closure map of Subsection~\ref{subsec:closure} also relates the
ordinary partition ranks to the cardinality levels of the ambient
Boolean lattice. For every $F\subseteq E$, Theorem~\ref{thm:representations}
gives
\begin{equation}\label{eq:edge-rank-size}
 r(P_F)\le |F|\le s(P_F).
\end{equation}
The difference $|F|-r(P_F)$ is the dimension of the cycle space of
$([n],F)$. Thus $\AJR(P)$ is its largest possible value among the
edge sets generating $P$. In particular, exactly $\AJR(P)+1$ distinct
Boolean cardinalities occur in the preimage of $P$. This refers to
cardinalities of generators, not necessarily to cardinalities of
closed edge sets.

\begin{corollary}[Boolean cardinalities at an ordinary rank]\label{cor:rankcompression}
For each $0\le j\le n-1$, the set of cardinalities of edge sets whose
component partition has rank $j$ is exactly
\[
 \left\{j,j+1,\ldots,\binom{j+1}{2}\right\}.
\]
Hence $1+\binom j2$ distinct Boolean cardinality levels have
representatives mapping to the same ordinary partition rank $j$.
\end{corollary}
\begin{proof}
The upper bound follows from \eqref{eq:edge-rank-size} and the maximum
size formula of Theorem~\ref{thm:extremal}. The concentrated type
$(j+1,1^{n-j-1})$ has both extreme representation cardinalities and
realizes every integer between them by
Theorem~\ref{thm:representations}. This also includes $j=0$.
\end{proof}

This quantifies a second contraction, distinct from volume contraction:
there are $N+1$ Boolean cardinality levels and only $n$ ordinary
partition ranks. Moreover the number of Boolean cardinalities
represented at a single rank grows quadratically with that rank.
The number of ordinary ranks strictly greater than $n/2$ is
$n-1-\lfloor n/2\rfloor<n/2$. Every partition in these ranks has
positive redundancy by Theorem~\ref{thm:zero}.

For an illustration of the extent of the contraction, choose $F$
uniformly from $2^E$. Then $|F|$ has the binomial distribution with
parameters $N,1/2$. Corollary~\ref{cor:rankcompression} implies
\[
 |F|>\binom{\lfloor n/2\rfloor+1}{2}
 \quad\Longrightarrow\quad r(P_F)>n/2.
\]
The threshold is asymptotic to $n^2/8$, whereas the mean of $|F|$ is
asymptotic to $n^2/4$ and its variance is $N/4$. Chebyshev's inequality
therefore shows that the probability of mapping into those fewer than
$n/2$ upper ranks tends to one. In fact almost all edge sets map to
the one-block partition: the probability that the graph is disconnected
is at most
\[
 \sum_{a=1}^{\lfloor n/2\rfloor}\binom na 2^{-a(n-a)}
 \le\sum_{a=1}^{\lfloor n/2\rfloor}(n2^{-n/2})^a=o(1),
\]
by taking a nonempty component of size at most $n/2$ and requiring
that no edge leave it. Uniform sampling of edge sets is thus very
far from uniform sampling of partitions.

\begin{definition}[Closure multiplicity]\label{def:closuremult}
For $P\in\Pi_n$, let $\Gamma(P)=|\{F\subseteq E:P_F=P\}|$.
Let $c(a)$ denote the number of connected simple undirected graphs on
a prescribed set of $a$ labels, with $c(1)=1$ (see
\cite[Example II.15]{FS2009} and OEIS sequence A001187
\cite{OEISA001187}).
\end{definition}

The numbers $c(a)$ satisfy the classical recurrence, for $a\ge2$,
\[
 c(a)=2^{\binom a2}-\sum_{k=1}^{a-1}\binom{a-1}{k-1}c(k)2^{\binom{a-k}2}.
\]
Indeed, fix one labelled vertex. If its connected component has
$k$ vertices, there are $\binom{a-1}{k-1}$ choices of the other
vertices in that component and $c(k)$ choices of its connected
internal graph. There are no edges from the component to the
remaining vertices, which support an arbitrary graph, giving
$2^{\binom{a-k}2}$ choices. Summing over $k<a$ counts all disconnected
graphs, and subtracting from the total number $2^{\binom a2}$
of graphs gives the recurrence. The initial values are
$c(1)=1$, $c(2)=1$, $c(3)=4$ and $c(4)=38$.

\begin{proposition}[Closure multiplicity and merging]\label{prop:closuremult}
The function $\Gamma$ is symmetric and satisfies
\begin{equation}\label{eq:closuremult}
 \Gamma(P)=\prod_{B\in P}c(|B|)=\prod_{a\ge1}c(a)^{m_a},
 \qquad
 \sum_{\lambda\vdash n}N_\lambda\Gamma(\lambda)=2^N.
\end{equation}
If $Q$ is obtained from $P$ by merging blocks of sizes $a,b$, then
\begin{equation}\label{eq:closuregrowth}
 \frac{\Gamma(Q)}{\Gamma(P)}=\frac{c(a+b)}{c(a)c(b)}
 \ge 2^{ab}-1.
\end{equation}
\end{proposition}
\begin{proof}
To count the edge sets $F\subseteq E$ with $P_F=P$, first
observe that the blocks of $P$ must be exactly the connected
components of the graph $([n],F)$. Thus no edge of $F$ can
join two distinct blocks of $P$, and within each block
$B\in P$ the graph induced by $F$ must be connected.
Conversely, choosing a connected graph on each prescribed
block and taking the union of their edge sets yields a graph
whose component partition is exactly $P$. The choices on
different blocks are independent, and each can be recovered
by restricting the resulting edge set to that block.
There are $c(|B|)$ choices on block $B$, including exactly
one choice when $B$ is a singleton. Multiplying over all
blocks proves the first product formula, and grouping blocks
of the same cardinality gives the second. In particular,
$\Gamma(P)$ depends only on the type of $P$, so $\Gamma$ is
symmetric. Write $\Gamma(\lambda)$ for the common value
on the type class $\mathcal O_\lambda$.

Every edge set $F\subseteq E$ has exactly one component
partition $P_F$. Thus the preimages of all set partitions
are pairwise disjoint and cover $2^E$. Counting first by
component partition and then by type gives
\[
 2^N=\sum_{P\in\Pi_n}\Gamma(P)
     =\sum_{\lambda\vdash n}N_\lambda\Gamma(\lambda),
\]
where the factor $N_\lambda$ is the number of set partitions of
type $\lambda$, as given in Proposition~\ref{prop:orbit}.

Now let $A,B$ be the two blocks of $P$ merged to obtain $Q$,
with $|A|=a$ and $|B|=b$. All other blocks are unchanged,
so their factors in the product formula cancel, giving
\[
 \frac{\Gamma(Q)}{\Gamma(P)}
 =\frac{c(a+b)}{c(a)c(b)}.
\]
To bound this ratio from below, we construct connected graphs
on the prescribed set $A\cup B$ as follows.

First choose any connected graph on $A$ with edge set
$F_A\subseteq\binom A2$, and independently any connected graph
on $B$ with edge set $F_B\subseteq\binom B2$.
There are $c(a)c(b)$ such pairs of choices.
The set of possible edges between the two blocks is
\[
 E_{A,B}=\{\{u,v\}:u\in A,\ v\in B\}.
\]
It has cardinality $ab$. Choose a nonempty subset $H$ of
$E_{A,B}$, giving $2^{ab}-1$ choices, and form the edge set
\[
 F^*=F_A\cup F_B\cup H.
\]
The graph $(A\cup B,F^*)$ is connected: within each of the
two blocks all vertices are connected to one another, and
any one edge in $H$ provides a connection between the two
blocks. The three sets of available edges, internal to $A$,
internal to $B$, and between $A$ and $B$, are disjoint.
Consequently the original three choices are uniquely
recoverable from $F^*$, by taking its intersections with
$\binom A2$, $\binom B2$, and $E_{A,B}$, respectively.
In particular, distinct choices yield distinct connected
graphs on $A\cup B$.

We have thus constructed $c(a)c(b)(2^{ab}-1)$ distinct
connected graphs on $a+b$ labelled vertices. There may be
others, because a connected graph on $A\cup B$ need not
induce a connected graph on each of $A$ and $B$ separately.
It follows that
\[
 c(a+b)\ge c(a)c(b)(2^{ab}-1).
\]
Dividing by the positive product $c(a)c(b)$ proves
\eqref{eq:closuregrowth}.
\end{proof}

\emph{Example.}
Take $P=12|3$ and merge its two blocks to obtain $Q=123$.
Here $a=2$, $b=1$. The internal edge set on $\{1,2\}$
must contain the edge $\{1,2\}$, and the internal edge set
on $\{3\}$ is empty. The two possible joining edges are
$\{1,3\}$ and $\{2,3\}$. Selecting either joining edge
alone or both together produces three distinct connected
graphs. The fourth connected graph on these three labels
has exactly the edges $\{1,3\}$ and $\{2,3\}$; it is not
produced by the construction because it does not induce
a connected graph on $\{1,2\}$. Accordingly,
\[
 \frac{\Gamma(Q)}{\Gamma(P)}=\frac{4}{1}=4>2^2-1=3.
\]
This illustrates why the construction gives a lower
bound rather than an equality in general.

In particular $\Gamma$ is a further natural symmetric weight to which
Theorem~\ref{thm:reduction} applies. It counts Boolean preimages,
whereas $N_\lambda$ counts labelled partitions of a given type. They
are distinct multiplicities and neither should be substituted for
the other. In the present paper the principal weights remain the
inverse powers of atomic size in \eqref{eq:power}.

We have now distinguished three notions: contraction of the
admissible cube vertices, contraction of the Euclidean volume, and
compression of generator cardinalities into ordinary ranks. The last
is especially pronounced in the upper half of the partition lattice.
A cover increases ordinary rank by one, increases atomic size by
$ab$ and increases closure multiplicity by at least the factor
in \eqref{eq:closuregrowth}. Nevertheless, large closure multiplicity
alone does not imply failure of the Sperner property: preimages of
a single partition are not distinct elements of $\Pi_n$, and even
the Diamond is Sperner. A separate extremal argument is required to
explain when a mixed-rank antichain can exceed a full ordinary level.
The geometric identities alone do not settle that question.

\subsection{What rank and size retain from the type}
The reduction in Theorem~\ref{thm:reduction} retains the full type, not just its rank and size. For example, the types $(4,4,1,1,1)$ and $(5,2,2,1,1)$ of $11$ both have rank $6$ and size $12$, but different type multiplicities and different block structures. Thus even the pair $(r,s)$ cannot reconstruct the type. Likewise, at fixed rank the values of $s$ generally vary, and the same size may be realized at different ranks (for example a tripleton and three doubletons both give size three, on a sufficiently large ground set). This is why the inverse-power family is a specialization of symmetric weighting rather than a description of all symmetric weights.

\section{Rank-conditioned atomic size distributions}\label{sec:enumeration}
At a fixed ordinary rank, atomic size need not be constant.
Consequently, for a nonzero exponent, individual weights in the
size-power family can vary within a rank. We shall distinguish the
support of the atomic-size distribution (the attainable sizes) from
the multiplicities of its values. Both are determined by integer partitions,
but the latter require the orbit factors in \eqref{eq:multiplicity}.

\subsection{Joint enumeration of rank, size and redundancy}
For integers $n,k,s\ge0$, let
\[
 D(n,k,s)=|\{P\in\Pi_n:|P|=k,\ s(P)=s\}|.
\]
For enumeration only, we use the convention that the empty ground set
has one partition, with zero blocks and size zero. Thus $D(0,0,0)=1$;
all other coefficients with $n=0$, and all infeasible indices, are zero.
In ordinary-rank notation write $D_{n,j,s}=D(n,n-j,s)$.

\begin{proposition}[Three equivalent enumerations]\label{prop:enumeration}
The coefficients satisfy the type sum
\begin{equation}\label{eq:type-sum}
 D(n,k,s)=\sum_{\substack{\lambda\vdash n,\ \ell(\lambda)=k\\
                             s(\lambda)=s}}N_\lambda,
\end{equation}
the recurrence, for $n\ge1$,
\begin{equation}\label{eq:count-rec}
 D(n,k,s)=\sum_{a=1}^n\binom{n-1}{a-1}
 D\left(n-a,k-1,s-\binom a2\right),
\end{equation}
and the formal exponential generating function
\begin{equation}\label{eq:count-egf}
 \boxed{\sum_{n,k,s\ge0}D(n,k,s)\frac{x^n}{n!}u^kv^s
 =\exp\left(u\sum_{a\ge1}\frac{x^a}{a!}v^{\binom a2}\right).}
\end{equation}
In particular $\sum_s D(n,k,s)=S(n,k)$.
\end{proposition}
\begin{proof}
The type classes partition the set being counted, giving
\eqref{eq:type-sum}. To prove \eqref{eq:count-rec}, choose the $a-1$
other labels in the block containing label $1$. Its contribution to
size is $\binom a2$, and the remaining labels form an arbitrary
partition with the indicated residual parameters. Finally, expanding
the product
\[
 \prod_{a\ge1}\exp\left(u\frac{x^a}{a!}v^{\binom a2}\right)
 =\prod_{a\ge1}\sum_{m_a\ge0}
   \frac{u^{m_a}x^{am_a}v^{m_a\binom a2}}{(a!)^{m_a}m_a!}
\]
and multiplying the coefficient of $x^nu^kv^s$ by $n!$ gives precisely
\eqref{eq:type-sum}. All series manipulations are formal in $x$;
for each ground-set size only finitely many terms contribute. Summing
over sizes counts every $k$-block partition once.
\end{proof}

The joint distribution of rank and atomic join redundancy follows by
a change of coordinates. Put
\[
 E_{n,j,h}=|\{P:r(P)=j,\ \AJR(P)=h\}|=D_{n,j,j+h}.
\]
The block contributions to these two statistics are $a-1$ and
$\binom{a-1}{2}$, respectively. The same product expansion gives
\begin{equation}\label{eq:ajr-egf}
 \sum_{n,j,h\ge0}E_{n,j,h}\frac{x^n}{n!}y^jz^h
 =\exp\left(\sum_{a\ge1}\frac{x^a}{a!}
                y^{a-1}z^{\binom{a-1}{2}}\right).
\end{equation}

\begin{corollary}[The first redundancy strata]\label{cor:first-ajr}
For $0\le j\le\lfloor n/2\rfloor$,
\[
 E_{n,j,0}=\frac{n!}{2^j j!(n-2j)!}.
\]
For $j\ge2$ and $n-2j+1\ge0$,
\[
 E_{n,j,1}=\frac{n!}{6\,2^{j-2}(j-2)!(n-2j+1)!}.
\]
The count $E_{n,j,0}$ vanishes outside its stated range, and likewise
$E_{n,j,1}$ vanishes outside its own stated range. Consequently, at
every admissible rank $j>\lfloor(n+1)/2\rfloor$, all partitions have
atomic join redundancy greater than one. When both counts are positive,
their ratio is
\begin{equation}\label{eq:first-ajr-ratio}
 \frac{E_{n,j,1}}{E_{n,j,0}}=\frac{2j(j-1)}{3(n-2j+1)}.
\end{equation}
\end{corollary}
\begin{proof}
Zero redundancy allows only singleton and doubleton blocks, by
Theorem~\ref{thm:zero}. Each doubleton contributes one to ordinary
rank, so a partition of rank $j$ with zero redundancy must have
$j$ doubletons and $n-2j$ singletons. This type exists precisely
when both multiplicities are nonnegative, namely when
$0\le j\le\lfloor n/2\rfloor$.

Redundancy one requires exactly one tripleton, since a tripleton
contributes one to redundancy whereas a block of cardinality
at least four contributes at least three. Every other block
must therefore be a singleton or a doubleton. The tripleton
contributes two to ordinary rank, so the number of doubletons
must be $j-2$. These blocks together use $3+2(j-2)$ labels,
leaving $n-2j+1$ singleton blocks. Thus this type exists precisely
when $j\ge2$ and $n-2j+1\ge0$, or equivalently when
$2\le j\le\lfloor(n+1)/2\rfloor$.

Applying the type multiplicity formula \eqref{eq:multiplicity}
to each of these two types gives the stated counts, which are
zero when the corresponding type does not exist. Since redundancy
is a nonnegative integer, when both counts vanish there can be no
partition of that rank with redundancy zero or one. Finally, when
both counts are positive, division and cancellation of the
factorials give \eqref{eq:first-ajr-ratio}.
\end{proof}
The zero-redundancy stratum is therefore counted by matchings of size
$j$ in $K_n$. Formula \eqref{eq:first-ajr-ratio} quantifies the first
departure from the matching stratum: for fixed $n$ it increases
strictly with $j$ wherever the two counts are positive.

\subsection{Attainable sizes and the largest spectral gap}
Define the size spectrum at block count $k$ by
\[
 \mathcal S_{n,k}=\{s\ge0:D(n,k,s)>0\}.
\]
Its endpoints are $E(n,k)$ and $U(n,k)$ from
Theorem~\ref{thm:extremal}. The redundancy spectrum at rank $j=n-k$
is the translate $\mathcal S_{n,k}-j$. Notice that the generator
cardinalities in Corollary~\ref{cor:rankcompression} are not the same
as this spectrum: a generating edge subset may have cardinality
strictly smaller than the atomic size of its closure.

\begin{theorem}[Largest spectral gap]\label{thm:spectral-gap}
If $2\le j=n-k\le n-2$, the maximum difference between successive
attained values in $\mathcal S_{n,k}$ is exactly $j-1$.
\end{theorem}
\begin{proof}
There are at least two blocks and $j\ge2$. The greatest size strictly
below the maximum is attained by the type $(j,2,1^{k-2})$ and equals
$\binom j2+1$. Indeed, express each block cardinality as $1+x_i$,
where the nonnegative excesses sum to $j$. For any nonconcentrated
type at least two excesses are positive. Transfer a unit from a
positive excess to a largest excess, keeping at least two positive
excesses, until only the excesses $j-1,1$ are positive. Each transfer
strictly increases size, by the transfer calculation in
Theorem~\ref{thm:extremal}. Such a transfer is possible unless the
target excess profile has already been reached: when exactly two
excesses are positive, the smaller one can be reduced until it is one.
This proves the assertion about the second-largest value and gives
a gap of $\binom{j+1}{2}-(\binom j2+1)=j-1$.

For the reverse inequality, start with an equidistributed type and
transfer one element from a nonsingleton block of size $c$ to a largest
block of size $a\ge c\ge2$. The increment is $a-c+1$, which belongs
to $[1,j-1]$ because $(a-1)+(c-1)\le j$ and $c\ge2$.
Repeating reaches the concentrated type. The resulting increasing
sequence of attainable sizes joins the two endpoints by steps at most
$j-1$, so no gap in the full spectrum can be larger.
\end{proof}
For the excluded cases $k=1$ or $j\in\{0,1\}$ the spectrum is a
singleton; the largest gap is then not defined.

\begin{proposition}[Initial consecutive interval]\label{prop:initial-spectrum}
Write $n=qk+b$, $0\le b<k$, and suppose $q\ge2$. Put
\[
 L=\left\lfloor\frac{k-b}{2}\right\rfloor+
   \left\lfloor\frac b2\right\rfloor.
\]
Every integer in $[E(n,k),E(n,k)+L]$ is attained.
\end{proposition}
\begin{proof}
In the equidistributed type, select disjoint pairs of equal parts.
There are $L$ such pairs available. On a selected pair of size $a\ge2$
replace $(a,a)$ by $(a-1,a+1)$; the size increment is exactly one.
Selecting any number of the disjoint pairs proves the assertion.
\end{proof}

The preceding statements concern a fixed rank. We now study the
spectrum along a sequence of ranks for which the block count $k$
grows faster than $\sqrt n$ but is small compared with $n$.
Since the ordinary rank is $j=n-k$, these are ranks in the
upper part of the lattice, with $j/n\to1$.

By \emph{spectral completeness} on an interval of atomic sizes
we mean that every integer in that interval is realized as
the atomic size of some partition having exactly $k$ blocks.
The qualification \emph{away from the top} thus refers to the upper
endpoint $U(n,k)$ of the size spectrum, not to the top rank of the
lattice. In fact, in the regime $k=o(n)$ the largest attainable
size satisfies
\[
 U(n,k)=\binom{n-k+1}2\sim\frac{n^2}{2}.
\]
We shall show that all integer sizes from the minimum $E(n,k)$
up to a fixed positive fraction below this upper scale are
attained, despite the large final spectral gap.

\begin{theorem}[Spectral completeness away from the upper size endpoint]\label{thm:spectral-complete}
Let $k=k(n)$ be a sequence of integer block counts satisfying
\[
 \sqrt n=o(k),\qquad k=o(n).
\]
Fix $0<\varepsilon<1/2$. For all sufficiently large $n$, every
integer $s$ satisfying
\[
 E(n,k)\le s\le\lfloor(1/2-\varepsilon)n^2\rfloor
\]
is the atomic size of some set partition of $[n]$ into $k$
blocks. Equivalently,
\begin{equation}\label{eq:complete}
 [E(n,k),\lfloor(1/2-\varepsilon)n^2\rfloor]\cap\mathbb Z
 \subseteq\mathcal S_{n,k}.
\end{equation}
More precisely, such a partition can be constructed in three steps:
\begin{enumerate}
\item[(i)] Prescribe one block of suitable size $a$ and balance the
remaining $k-1$ blocks. The atomic size thus obtained does not
exceed $s$, and its discrepancy from $s$ is less than $n$.
\item[(ii)] Keep the first block fixed, prescribe a second block
of suitable size $b$, and balance the remaining $k-2$ blocks.
The new atomic size still does not exceed $s$, and the discrepancy
is now $O(\sqrt n)$.
\item[(iii)] Keep both prescribed blocks fixed and adjust disjoint
pairs of equal-sized blocks among the remaining blocks. Each
adjustment increases the atomic size by exactly one, until the
target size $s$ is reached.
\end{enumerate}
The bounds on the discrepancies hold uniformly for all targets in
the stated interval, with $\varepsilon$ fixed.
\end{theorem}
\begin{proof}
We first record an identity for the minimum size $E(m,l)$ of a
partition of $m$ labels into $l$ blocks. For $m\ge l\ge1$,
\begin{equation}\label{eq:E-increment}
 E(m+1,l)-E(m,l)=\lfloor m/l\rfloor.
\end{equation}
Indeed, the balanced type of $m$ labels has smallest block size
$\lfloor m/l\rfloor$. Adding a label to a smallest block preserves
the property that all block sizes differ by at most one, so it
produces a balanced type on $m+1$ labels. If that block has size
$q=\lfloor m/l\rfloor$, its atomic size increases by
$\binom{q+1}{2}-\binom q2=q$. The other blocks are unchanged,
proving the identity.

Fix an integer target $s$ in the interval of the theorem.
For large $n$ there are at least three blocks, since
$\sqrt n=o(k)$. We now carry out steps (i)--(iii).

\medskip\noindent
\emph{Step (i): Choosing the first block (discrepancy less than $n$).}
If one block has size $a$ and the remaining $k-1$ blocks are
balanced on the other $n-a$ labels, their combined atomic size is
\[
 F(a)=\binom a2+E(n-a,k-1),
 \qquad \lceil n/k\rceil\le a\le n-k+1.
\]
The lower endpoint for $a$ is a largest block size in the balanced
$k$-block type, so at this endpoint $F(a)=E(n,k)$.
At the upper endpoint $a=n-k+1$, every other block is a singleton,
and $F(a)=U(n,k)$.

Whenever $a+1$ is also admissible, increasing the first block size
by one and rebalancing the others changes the atomic size by
\[
 F(a+1)-F(a)=a-\left\lfloor\frac{n-a-1}{k-1}\right\rfloor.
\]
This follows from \eqref{eq:E-increment}, applied to the balanced
part of the partition. Since $a\ge\lceil n/k\rceil$, we have
$n\le ka$, hence $n-a-1<(k-1)a$. The integer on the right of
the displayed identity is therefore at least one, and it is at
most $a\le n$. In particular, $F$ increases strictly.

Moreover, $k=o(n)$ implies $U(n,k)\sim n^2/2$, so the fixed upper
bound $(1/2-\varepsilon)n^2$ is strictly less than $U(n,k)$ for
large $n$. Choose the greatest admissible integer $a$ for which
$F(a)\le s$. Such an integer exists because $s\ge E(n,k)$,
and $a+1$ is admissible because $s<U(n,k)$. We obtain
\[
 F(a)\le s<F(a+1).
\]
It follows from the increment bound that $0\le s-F(a)<n$.

We also need enough labels to remain after this first choice.
Since the atomic size of the first block alone does not exceed $s$,
\[
 \binom a2\le F(a)\le s\le(1/2-\varepsilon)n^2.
\]
Using $a\le n$, this implies $(a/n)^2\le1-2\varepsilon+1/n$.
For all sufficiently large $n$ we therefore obtain
\[
 n-a\ge c_\varepsilon n,
 \qquad c_\varepsilon=1-\sqrt{1-\varepsilon}>0.
\]
Thus a positive fraction of the $n$ labels remains available
for the next two steps.

\medskip\noindent
\emph{Step (ii): Choosing the second block (discrepancy of order at
most $\sqrt n$).}
Keep the first block fixed and put $m=n-a$. Among the remaining
$m$ labels, prescribe a second block of size $b$ and balance the
remaining $k-2$ blocks. Define
\[
 b_0=\left\lceil\frac{m}{k-1}\right\rceil,
 \qquad b_0\le b\le m-(k-2),
\]
and let the resulting atomic size be
\[
 G(b)=\binom a2+\binom b2+E(m-b,k-2).
\]
At $b=b_0$, the second block is a largest block of the balanced
$(k-1)$-block partition of the remaining $m$ labels. Hence
$G(b_0)=F(a)$. As in Step (i), applying \eqref{eq:E-increment}
to the balanced part gives, whenever $b+1$ is admissible,
\[
 G(b+1)-G(b)=b-\left\lfloor\frac{m-b-1}{k-2}\right\rfloor.
\]
Since $m\le(k-1)b_0$ and $b\ge b_0$, we have
$m-b-1<(k-2)b_0$. Thus the floor in this difference is at
most $b_0-1$, and consequently
\[
 b-b_0+1\le G(b+1)-G(b)\le b.
\]
In particular, $G$ is strictly increasing.

We will need to increase $b$ by at most a quantity of order
$\sqrt n$. Put $h=\lceil2\sqrt n\rceil$ and $B=b_0+h$.
Because $k$ grows faster than $\sqrt n$, we have
$b_0=O(n/k+1)=o(\sqrt n)$, so $B=O(\sqrt n)$.
Also $m\ge c_\varepsilon n$ and $k=o(n)$, which imply
$B\le m-(k-2)$ for large $n$. Hence all these candidate
values of $b$ are admissible. Summing the lower increment
bound from $b_0$ to $B-1$ yields
\[
 G(B)-G(b_0)\ge\sum_{i=1}^{h}i
 =\frac{h(h+1)}2>n.
\]
By Step (i), $s-G(b_0)<n$, so $G(B)>s$.
Choose the greatest integer $b$ between $b_0$ and $B-1$
with $G(b)\le s$. Then
\[
 0\le s-G(b)<G(b+1)-G(b)\le b.
\]
Since $b<B=O(\sqrt n)$, the remaining discrepancy is a
nonnegative integer of order at most $\sqrt n$, uniformly
in the target $s$.

\medskip\noindent
\emph{Step (iii): Eliminating the remaining integer discrepancy.}
There remain $k-2$ balanced blocks on $m-b$ labels.
By the bounds established in Steps (i) and (ii), their total
number of labels is at least $c_\varepsilon n-O(\sqrt n)$.
Since $k=o(n)$, their smallest block size tends to infinity:
in particular, every one of these blocks has size at least
two for all sufficiently large $n$.

By balance, the remaining blocks have at most two distinct
cardinalities. Within each cardinality class, pair the blocks
arbitrarily, leaving at most one unpaired block in that class.
At most two blocks in total remain unpaired, so there are at
least $(k-4)/2$ disjoint pairs of equal-sized blocks.
For a pair of blocks of common size $d\ge2$, move one label
from the first block to the second. Their cardinalities change
from $(d,d)$ to $(d-1,d+1)$, with atomic size increment
\[
 \binom{d-1}2+\binom{d+1}2-2\binom d2=1.
\]
Both blocks remain nonempty and the total block count is
unchanged. Since the pairs are disjoint, these operations
can be carried out independently.

The discrepancy $s-G(b)$ is an integer of order at most
$\sqrt n$, while the number of available pairs grows faster
than $\sqrt n$ by hypothesis. Thus for large $n$ there are
at least $s-G(b)$ pairs available. Apply the operation to
exactly that many pairs (or do nothing if the discrepancy
is zero). The resulting partition has exactly $k$ blocks
on $[n]$ and atomic size $G(b)+(s-G(b))=s$.
This establishes spectral completeness on the asserted interval.
\end{proof}

\begin{corollary}[Density of the spectrum]\label{cor:spectral-density}
Under the hypotheses of Theorem~\ref{thm:spectral-complete},
\[
 \frac{|\mathcal S_{n,k}|}{U(n,k)-E(n,k)+1}\longrightarrow1,
\]
although the maximum spectral gap is asymptotic to $n$.
\end{corollary}
\begin{proof}
The balanced endpoint is $E(n,k)=O(n^2/k+n)=o(n^2)$ and the
concentrated endpoint is $U(n,k)\sim n^2/2$. Apply \eqref{eq:complete}
and let $\varepsilon\downarrow0$. The gap assertion follows from
Theorem~\ref{thm:spectral-gap} and $k=o(n)$.
\end{proof}
In particular these conclusions apply when $k\asymp n/\log n$.
Here and throughout, for positive functions $f(n)$ and $g(n)$,
the notation $f(n)\asymp g(n)$ means that there exist constants
$0<c\le C<\infty$, independent of $n$, such that
\[
 c\,g(n)\le f(n)\le C\,g(n)
\]
for all sufficiently large $n$. Thus the two functions have
the same asymptotic order of magnitude; this is weaker than
$f(n)\sim g(n)$, which means that $f(n)/g(n)\to1$.
Attainability does not imply abundance. The next subsection describes
the probability law on this spectrum induced by labelled partitions.

\subsection{The probability law on types}\label{subsec:type-law}
Let $B_n=|\Pi_n|$ be the Bell number. Uniform sampling of a labelled
partition induces the type law
\[
 \mathbb P(\lambda)=\frac{N_\lambda}{B_n},\qquad
 \mathbb P(\lambda\mid k)=\frac{N_\lambda}{S(n,k)}
 \quad(\ell(\lambda)=k,\ 1\le k\le n).
\]
In general, these laws differ from uniform sampling of types and from
uniform sampling of edge sets followed by closure, which assigns type
probability $N_\lambda\Gamma(\lambda)/2^N$ by \eqref{eq:closuremult}.

\begin{proposition}[Conditional Poisson representation]\label{prop:poisson}
For any $x>0$, take independent Poisson variables $Z_a$, $1\le a\le n$,
with means $x^a/a!$. Conditioned on $\sum_a aZ_a=n$, their joint law
is the type law of a uniform labelled partition. Conditioned in
addition on $\sum_a Z_a=k$, where $k$ is an integer satisfying $1\le k\le n$,
it is the uniform $k$-block partition's type law.
\end{proposition}
\begin{proof}
The probability of the vector $(m_a)$ before conditioning is
\[
 \exp\left(-\sum_{a=1}^n x^a/a!\right)
 \frac{x^{\sum_a am_a}}{\prod_a(a!)^{m_a}m_a!}.
\]
Under the first constraint its numerator is constant across the
vectors. The remaining factor is $N_\lambda/n!$; normalizing gives
the first law. Under the second constraint the normalizing sum of
$N_\lambda$ is $S(n,k)$ instead of $B_n$.
\end{proof}

\begin{proposition}[Factorial moments of block counts]\label{prop:factorial}
For any nonnegative integers $l_a$ set $A=\sum_a al_a$ and
$L=\sum_a l_a$. Following Graham, Knuth and Patashnik \cite[Section 2.6]{GKP}, let $m^{\underline l}$ denote the falling factorial:
\[
 m^{\underline l}=m(m-1)\cdots(m-l+1),\qquad m^{\underline 0}=1.
\]
For an integer $k$ with $1\le k\le n$, the uniform $k$-block law satisfies
\begin{equation}\label{eq:factorial}
 \mathbb E\left[\prod_am_a^{\underline{l_a}}\mid k\right]
 =\frac{n!}{(n-A)!\prod_a(a!)^{l_a}}
   \frac{S(n-A,k-L)}{S(n,k)}.
\end{equation}
Infeasible residual parameters give zero (in particular if $A>n$).
\end{proposition}
\begin{proof}
Mark $l_a$ distinct blocks of size $a$, in order, for each $a$.
The product of falling factorials counts the markings for a given
partition. Choose the disjoint marked blocks from the labels in
$n!/((n-A)!\prod_a(a!)^{l_a})$ ways, then partition the residual labels
into $k-L$ blocks. Dividing by $S(n,k)$ gives the expectation.
\end{proof}

\begin{corollary}[Moments of atomic size]\label{cor:size-moments}
For $n\ge2$ and $1\le k\le n$, under the uniform $k$-block law,
put $N=\binom n2$ and $p_i=S(n-i,k)/S(n,k)$ for $i=1,2$.
Then
\begin{align}
 \mathbb E[s\mid k]&=Np_1\le \frac{N}{k},\label{eq:size-mean}\\
 \operatorname{Var}(s\mid k)&=Np_1+N(N-1)p_2-N^2p_1^2.\label{eq:size-var}
\end{align}
\end{corollary}
\begin{proof}
Write $s$ as the sum of the $N$ indicators that a specified pair
of labels lies in one block. Identifying the pair gives $S(n-1,k)$
partitions of the resulting $n-1$ labels. Two distinct specified pairs,
whether they share a label or are disjoint, impose two independent
identifications of labels in the sense that their equivalence classes
reduce the ground-set cardinality by two. Thus their joint indicator
has expectation $p_2$. Summing the ordered distinct-pair terms gives
$\mathbb E[s(s-1)\mid k]=N(N-1)p_2$. The variance formula follows,
and $p_1\le1/k$ follows from the Stirling recurrence
$S(n,k)=kS(n-1,k)+S(n-1,k-1)$.
\end{proof}
By Markov's inequality, $\mathbb P(s>n^2/4\mid k)\le2/k$.
In the regime of Theorem~\ref{thm:spectral-complete}, the consecutive
portion $[E(n,k),\lfloor n^2/4\rfloor]$ of the spectrum therefore
contains all but a vanishing fraction of the labelled partitions.
This is a statement about total probability, not a uniformity claim
for the probabilities of individual sizes.

\subsection{Individual weights versus type multiplicities}
The local transfer $(a,a)\mapsto(a-1,a+1)$ for $a\ge2$ increases size
by one, but changes the type multiplicity by the factor
\begin{equation}\label{eq:transfer-ratio}
 \frac{N_{\lambda'}}{N_\lambda}
 =\frac{a}{a+1}\frac{m_a(m_a-1)}{(m_{a-1}+1)(m_{a+1}+1)},
 \qquad m_a\ge2.
\end{equation}
This follows by cancelling all other factors in
\eqref{eq:multiplicity}. The same ratio applies to probabilities
under the fixed-block-count law. Under inverse-power weights, its
right side is multiplied by $(s(\lambda)/(s(\lambda)+1))^t$ to
obtain the ratio of total type weights. Thus a change increasing
atomic size, and decreasing individual weight when $t>0$, can
nevertheless increase the total type weight.

For a small illustration take $n=6$, $k=3$. The complete type and
size distribution at ordinary rank $3$ is
\[
 \begin{array}{c|r|r|r}
 \lambda & s(\lambda)&N_\lambda& W_\lambda(-t)\\\hline
 (2,2,2)&3&15&15\,3^{-t}\\
 (3,2,1)&4&60&60\,4^{-t}\\
 (4,1,1)&6&15&15\,6^{-t}
 \end{array}
\]
The equidistributed type minimizes size; the modular type maximizes
it; but the intermediate type has the largest unweighted multiplicity.
In fact the total weight of the intermediate type exceeds that of the
balanced type when $0\le t<\log4/\log(4/3)$ and is smaller when
$t>\log4/\log(4/3)$. This comparison concerns two type classes
within one rank, not a transition of the optimal antichain. It
illustrates why the geometric extremizers alone do not solve the
weighted problem.

For general $n\ge2$ and $1\le j<n$, define the weight of the full ordinary rank $j$ at signed exponent $\beta$ by
\begin{equation}\label{eq:rank-laplace}
 R_{n,j}(\beta)=\sum_{s\ge1}D_{n,j,s}s^\beta
 =S(n,n-j)\,\E[\exp(\beta\log s)\mid k=n-j].
\end{equation}
Equivalently, using the redundancy distribution,
\begin{equation}\label{eq:rank-ajr}
 R_{n,j}(\beta)=j^\beta\sum_{h\ge0}E_{n,j,h}(1+h/j)^\beta.
\end{equation}
The first expression is a finite exponential transform of logarithmic atomic size, multiplied by the cardinality of the rank. The second separates ordinary rank from the contribution of the relative redundancy $h/j$. Their competition, including the orbit multiplicities, is the subject of the ensuing weighted analysis.

\section{Weighted bending and exact comparison}\label{sec:bending}
\subsection{Heaviest antichains and weighted rank distributions}
For $n\ge2$, let $N=\binom n2$, $B_n=|\Pi_n|$, $W_n$ be its width and $M_n=\max_k S(n,k)$. From now on antichains in the weighted problem are in $\Pi_n^+$. For signed $\beta\in\mathbb R$ set
\begin{align*}
 H_n(\beta)&=\max_{\mathcal A}\sum_{P\in\mathcal A}s(P)^\beta, &
 R_n(\beta)&=\max_{1\le j<n}R_{n,j}(\beta),\\
 \Delta_n(\beta)&=H_n(\beta)-R_n(\beta)\ge0.
\end{align*}
In particular $H_n(0)=W_n$ and $R_n(0)=M_n$. For a nonempty antichain $\mathcal A$, write
\[
 w_\beta(\mathcal A)=\sum_{P\in\mathcal A}s(P)^\beta.
\]
Define its weighted rank distribution by
\[
 p_{\beta,\mathcal A}(j)=\frac{\sum_{P\in\mathcal A:\,r(P)=j}s(P)^\beta}{w_\beta(\mathcal A)}.
\]
\begin{definition}[Weighted bending]\label{def:weighted-bending}
The intrinsic weighted bending of $\mathcal A$ is
\[
 \mathfrak B_\beta(\mathcal A)=\sum_j p_{\beta,\mathcal A}(j)(j-\bar j)^2,
 \qquad \bar j=\sum_j j p_{\beta,\mathcal A}(j).
\]
Define $\mathfrak B_{\min}(n,\beta)$ and $\mathfrak B_{\max}(n,\beta)$ as the minimum and maximum of this quantity over heaviest antichains at exponent $\beta$.
\end{definition}
All weights are strictly positive. Thus $\mathfrak B_\beta(\mathcal A)=0$ exactly when $\mathcal A$ lies in one ordinary rank. If a heaviest antichain lies in a single rank, it is the entire rank. Consequently
\[
 \boxed{\mathfrak B_{\min}(n,\beta)=0\quad\Longleftrightarrow\quad \Delta_n(\beta)=0.}
\]
The stronger condition $\mathfrak B_{\max}(n,\beta)=0$ expresses complete rank rigidity. When the minimum is zero but the maximum is positive, mixed-rank and full-rank optima coexist. This distinction matters at transition exponents, where different complete ranks may also tie without any mixed-rank optimum.

\begin{proposition}[Minimum bending can be attained by complete types]\label{prop:symmetric-bending}
For every real $\beta$, a heaviest antichain attaining $\mathfrak B_{\min}(n,\beta)$ can be chosen to be a union of complete type classes.
\end{proposition}
\begin{proof}
Apply the averaging and interval construction in Theorem~\ref{thm:reduction} to any heaviest antichain. Almost every resulting type antichain is heaviest, since all have weight at most $H_n(\beta)$ and their expected weight equals it. Its lifted weighted rank distribution averages to the original rank distribution, with the same denominator $H_n(\beta)$ throughout. The variance of a mixture is the mean of the variances plus the variance of the conditional means. Therefore the original variance is at least the mean of the variances of the lifted antichains, and at least one of them has no larger variance. Start with a minimum-variance optimum to conclude. This argument does not assert an analogous reduction for the maximum variance.
\end{proof}

The following bound separates a general property of weighted
antichains from the partition-specific estimates needed in
Section~\ref{sec:transfer}. It depends only on ordinary ranks
and positive weights, not on the atomic representation of
partitions or on symmetry.

Let $X$ be a nonempty finite graded poset with integer-valued
rank function $r$ and rank levels $X_j=\{x\in X:r(x)=j\}$.
Assign to its elements an arbitrary strictly positive weight
function $w:X\to\mathbb R_{>0}$. These weights need not be
symmetric, order-preserving or functions of rank. For a family
$\mathcal F\subseteq X$, define its total weight by
\[
 w(\mathcal F)=\sum_{x\in\mathcal F}w(x).
\]
The maximum antichain weight and maximum full-rank weight are,
respectively,
\[
 H=\max_{\mathcal A\text{ antichain in }X}w(\mathcal A),
 \qquad R=\max_j w(X_j).
\]
Since a rank level is an antichain, $H\ge R>0$.
For any nonempty antichain $\mathcal A$, its weighted rank
distribution is
\[
 p_{w,\mathcal A}(j)
 =\frac{w(\mathcal A\cap X_j)}{w(\mathcal A)}.
\]
Equivalently, choose an element of $\mathcal A$ with probability
proportional to its weight, and let $J$ be the rank of the
chosen element. Then $p_{w,\mathcal A}(j)=\Pr(J=j)$.
The weighted bending of $\mathcal A$ is the variance of this
rank variable:
\[
 \mathfrak B_w(\mathcal A)=\Var J
 =\sum_j p_{w,\mathcal A}(j)(j-\bar j)^2,
 \qquad \bar j=\E J.
\]
This is the general counterpart of
Definition~\ref{def:weighted-bending}.

\begin{theorem}[Universal weighted dispersion bound]\label{thm:weighted-dispersion}
In any nonempty finite graded poset with strictly positive weights,
with $H$ and $R$ defined as above, every heaviest antichain
$\mathcal A$ satisfies the following two bounds:
\begin{enumerate}
\item[(i)] $\mathcal A$ occupies at least $\lceil H/R\rceil$ ranks.
\item[(ii)] Its weighted rank variance satisfies
\[
 \boxed{\mathfrak B_w(\mathcal A)\ge \frac{(H/R)^2-1}{12}.}
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Fix a heaviest antichain $\mathcal A$, so that
$w(\mathcal A)=H$, and set $a=H/R\ge1$.

\medskip\noindent
\emph{Step 1: Bounding the probability of each rank.}
Because $\mathcal A\cap X_j\subseteq X_j$, positivity of the
weights gives $w(\mathcal A\cap X_j)\le w(X_j)\le R$.
Therefore the weighted rank variable $J$ satisfies
\[
 \Pr(J=j)=\frac{w(\mathcal A\cap X_j)}{H}\le\frac1a.
\]
If $d$ ranks are occupied by $\mathcal A$, their probabilities
sum to one, so $1\le d/a$. Thus $d\ge a$, and since $d$ is
an integer, $d\ge\lceil H/R\rceil$. This proves (i).
The same bound on the individual probabilities is the starting
point for proving (ii).

\medskip\noindent
\emph{Step 2: Passing from integer-valued ranks to a continuous
variable.}
Introduce a random variable $V$, independent of $J$, uniformly
distributed on $[-1/2,1/2]$, and put $Y=J+V$.
Conditionally on $J=j$, the variable $Y$ is uniform on the
interval $[j-1/2,j+1/2]$ of length one. Its contribution to
the density of $Y$ on that interval is therefore $\Pr(J=j)$.
The interiors of the intervals corresponding to distinct
integer ranks are disjoint. Hence the density of $Y$ is at
most $1/a$ almost everywhere.

Moreover, $\E V=0$ and
$\Var V=\int_{-1/2}^{1/2}v^2\,dv=1/12$.
Independence gives
\[
 \E Y=\E J,\qquad
 \Var Y=\Var J+\frac1{12}.
\]
We have thus obtained a continuous variable with bounded
density whose variance differs from the original weighted
rank variance by a known constant.

\medskip\noindent
\emph{Step 3: Obtaining the variance lower bound.}
Write $\mu=\E Y$. For every $u\ge0$, the interval
$[\mu-u,\mu+u]$ has length $2u$. Since the density is bounded
above by $1/a$, its probability is at most $2u/a$. In particular,
for $0\le u\le a/2$,
\[
 \Pr(|Y-\mu|>u)\ge1-\frac{2u}{a}.
\]
The variance can be expressed in terms of these tail
probabilities:
\[
 \Var Y=\int_0^\infty 2u\,\Pr(|Y-\mu|>u)\,du.
\]
Indeed, for each outcome the squared deviation is the
integral of $2u$ from zero to $|Y-\mu|$. Taking
expectations and interchanging the nonnegative integrations
gives the displayed identity.

Restricting the integral to $[0,a/2]$ and using the lower
bound on the tail probability yields
\[
 \Var Y\ge\int_0^{a/2}2u\left(1-\frac{2u}{a}\right)\,du
 =\frac{a^2}{4}-\frac{a^2}{6}=\frac{a^2}{12}.
\]
Finally, subtracting the variance $1/12$ introduced in
Step 2 gives
\[
 \mathfrak B_w(\mathcal A)=\Var J
 =\Var Y-\frac1{12}\ge\frac{a^2-1}{12}.
\]
Substituting $a=H/R$ proves (ii).
\end{proof}

Returning to the partition lattice, take $X=\Pi_n^+$ with its
inherited ordinary ranks and assign the weights
$w_\beta(P)=s(P)^\beta$. These are strictly positive for every
real $\beta$, because the excluded finest partition is the
only partition with atomic size zero. The quantities $H$, $R$
and $\mathfrak B_w(\mathcal A)$ then become $H_n(\beta)$,
$R_n(\beta)$ and $\mathfrak B_\beta(\mathcal A)$, respectively.
In particular, minimizing over all heaviest antichains gives
\[
 \mathfrak B_{\min}(n,\beta)
 \ge\frac{(H_n(\beta)/R_n(\beta))^2-1}{12}.
\]
Every heaviest antichain also occupies at least
$\lceil H_n(\beta)/R_n(\beta)\rceil$ ordinary ranks.
These are the universal inequalities that will convert the
partition-specific estimates for the ratio of optimal weights
in Section~\ref{sec:transfer} into quantitative bounds on
weighted bending.

\subsection{Finite comparison and exact certificates}
The coefficient arrays of Section~\ref{sec:enumeration} enable rank comparisons. Optimization over types instead uses the orbit multiplicities and the type order of Section~2. For a positive normalization $v$, define
\begin{align*}
 E_+(\beta,v)&=\sum_{s\ge1}D(n,s)(vs^\beta-1)_+,\\
 E_-(\beta,v)&=\sum_{s\ge1}D(n,s)(1-vs^\beta)_+,
 \qquad D(n,s)=\sum_k D(n,k,s).
\end{align*}
For every family $\mathcal F\subseteq\Pi_n^+$,
\begin{equation}\label{eq:finite-signed}
 |\mathcal F|-E_-(\beta,v)\le v w_\beta(\mathcal F)\le |\mathcal F|+E_+(\beta,v).
\end{equation}
Indeed the two discrepancies sum the positive and negative individual errors over the entire poset. The same inequalities hold after replacing the family by the maximizing antichain or rank, and the cardinality by $W_n$ or $M_n$, respectively. In particular, $v w_\beta(\mathcal A)>M_n+E_+(\beta,v)$ certifies an ordinary Sperner failure, whereas $|\mathcal A|-E_-(\beta,v)>M_n+E_+(\beta,v)$ certifies a weighted failure. The former condition uses a weighted witness; the latter can start from an unweighted one. These are sufficient tests, not necessary tests.

For integral exponents and rational $v$ all these discrepancies are rational. The chain-cover criterion of Corollary~\ref{cor:dual} gives exact optimization certificates in the same arithmetic. For real exponents one must distinguish a certified inequality of exponential sums from a numerical approximation. A strictly positive primal improvement is enough to prove a defect; certification of equality requires a valid global upper bound. In particular, a comparison of full ranks alone does not certify unrestricted optimality.

\subsection{Separating rank and redundancy}
The family
\[
 w_{a,b}(P)=r(P)^{-a}\left(\frac{s(P)}{r(P)}\right)^{-b},\qquad a,b\ge0,
\]
has diagonal $a=b=t$ equal to $w_{-t}$; $b=0$ penalizes ordinary rank alone and $a=0$ penalizes relative redundancy alone. The ratio $s/r$ need not increase under refinement: adding a doubleton to a tripleton and singletons changes the ratio from $3/2$ to $4/3$. Thus order arguments for size do not extend automatically.
\begin{proposition}[Matching-poset limit]\label{prop:matching-limit}
For fixed $n\ge2$ and $a\ge0$, as $b\to\infty$ the maximum antichain weight for $w_{a,b}$ tends to the maximum weighted antichain value in the nonempty matching inclusion poset of $K_n$, with matching weight $|M|^{-a}$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:zero}, zero redundancy partitions correspond to matchings, with refinement precisely matching inclusion. Their weights are $r(P)^{-a}$; all other weights tend to zero. Since the poset is finite, convergence of antichain weights is uniform over antichains. The limiting optimization reduces to the zero-redundancy subposet. No finite-exponent rigidity or Sperner property of the matching poset is implied.
\end{proof}

\section{Uniform transfer and asymptotically necessary weighted bending}\label{sec:transfer}
We establish transfer for the entire signed family on compact exponent intervals. The key input is concentration of atomic size under the uniform partition measure, with control of the weighted exceptional tails. A concentration statement alone would not justify optimizing over all antichains.
\subsection{Exact moments and concentration}
Let $P$ be uniformly distributed on $\Pi_n$, including $\bot$, and set $Z_n= s(P)$, $N=\binom n2$ and $B_n=|\Pi_n|$ (with $B_0=1$).
\begin{lemma}[Exact moments]\label{lem:mom}
For $n\ge2$,
\begin{align*}
 \mu_n:=\E Z_n&=N\frac{B_{n-1}}{B_n},\\
 v_n:=\Var Z_n&=N\frac{B_{n-1}}{B_n}
 +N(N-1)\frac{B_{n-2}}{B_n}-\mu_n^2.
\end{align*}
\end{lemma}
\begin{proof}
Write $Z_n=\sum_{e}X_e$, where $e$ ranges over unordered pairs of labels and $X_e$ indicates that its endpoints are in the same block. Identifying the endpoints of a fixed pair leaves $n-1$ freely partitionable objects. Identifying the endpoints of two distinct pairs leaves $n-2$ such objects, whether the pairs intersect or not. Thus $\E X_e=B_{n-1}/B_n$ and $\E X_eX_f=B_{n-2}/B_n$ for $e\ne f$. Expand the first and second moments.
\end{proof}
Write $r=r_n>0$ for the solution of $re^r=n$. The classical Bell-ratio estimate (see \cite[Eq.~(1.4) and Theorem 5.2]{GS}) is
\begin{equation}\label{eq:ratio}
 \frac{B_n}{B_{n-1}}=\frac n r+O(1/r),\qquad r\sim\log n.
\end{equation}
Only this asymptotic estimate, not the numerical constant in the cited theorem, is required.
\begin{lemma}[Variance bound]\label{lem:var}
As $n\to\infty$, $\mu_n\sim nr/2$ and $v_n=O(nr^2)$.
\end{lemma}
\begin{proof}
Let $a_n=B_{n-1}/B_n$. Equation \eqref{eq:ratio} gives $a_n=r_n/n+O(r_n/n^2)$. The derivatives are
\[r'(x)=\frac{r(x)}{x(1+r(x))},\qquad \left(\frac{r(x)}x\right)'=-\frac{r(x)^2}{x^2(1+r(x))}.\] It follows that $a_{n-1}-a_n=O(r/n^2)$. The variance in Lemma \ref{lem:mom} is
\[
 N a_n(1-a_n)+N(N-1)a_n(a_{n-1}-a_n),
\]
which is $O(nr+nr^2)$, proving the claim.
\end{proof}
We use the classical Stirling-number estimate $M_n\sim B_n r/\sqrt{2\pi n}$ (Harper \cite{Harper}; see also the discussion of the maximum Whitney number in \cite[Section 5.4]{Engel}). In particular $B_n/M_n=O(\sqrt n/r)$. The following weaker lower bound would suffice for the main theorem and avoids reliance on the local limit estimate.
\begin{lemma}[Elementary rank bound]\label{lem:rank}
There is an absolute constant $c>0$ such that $M_n\ge cB_n/\sqrt n$ for every $n\ge2$.
\end{lemma}
\begin{proof}
We prove the bound in three steps. Let $\mathsf K_n$ be the number of blocks
of a uniformly chosen set partition of $[n]$. Then
\[
 \Pr(\mathsf K_n=k)=\frac{S(n,k)}{B_n}.
\]
In particular, the largest point probability of $\mathsf K_n$ is $M_n/B_n$.
Our aim is to bound this probability from below by a constant
multiple of $1/\sqrt n$.

\medskip\noindent
\emph{Step 1: Real-rootedness of the block-count polynomial.}
Introduce the polynomial
\[
 p_n(z)=\sum_{k=1}^n S(n,k)z^k.
\]
Here $z$ is only a polynomial variable. The Stirling recurrence is
\[
 S(n+1,k)=kS(n,k)+S(n,k-1).
\]
Multiplying by $z^k$ and summing over $k$, we obtain
\[
 p_{n+1}(z)=z\bigl(p_n(z)+p_n'(z)\bigr).
\]
We show by induction that $p_n$ has $n$ simple real roots, all
nonpositive, with zero as a root. For $n=1$, this follows from
$p_1(z)=z$.

Assume that the roots of $p_n$ are
$\rho_1<\rho_2<\cdots<\rho_n=0$. Consider the real function
$e^z p_n(z)$, which vanishes at the same $n$ points. Its
derivative is
\[
 \frac{d}{dz}\bigl(e^z p_n(z)\bigr)
 =e^z\bigl(p_n(z)+p_n'(z)\bigr).
\]
By Rolle's theorem, there is at least one zero of the derivative
between each pair of successive roots, yielding $n-1$ distinct
negative roots of $p_n+p_n'$.

To find one further root, consider the interval $z<\rho_1$,
where $e^z p_n(z)$ is nonzero. Its logarithmic derivative
(the derivative divided by the function) is
\[
 1+\frac{p_n'(z)}{p_n(z)}
 =1+\sum_{i=1}^{n}\frac1{z-\rho_i}.
\]
As $z$ increases from $-\infty$ to $\rho_1$, this expression
decreases continuously from $1$ to $-\infty$. It therefore
vanishes at a point strictly to the left of $\rho_1$. At this
point $p_n+p_n'$ also vanishes. We have found $n$ distinct
negative roots of a polynomial of degree $n$, so these are
all its roots and they are simple. Multiplication by $z$ in
the recurrence supplies the additional simple root at zero.
This completes the induction.

\medskip\noindent
\emph{Step 2: Representing the number of blocks as a sum of
independent Bernoulli variables.}
Since $p_n(1)=B_n$, the normalized polynomial $p_n(z)/B_n$
is the probability generating function of $\mathsf K_n$. By Step 1,
it has the factorization
\[
 \frac{p_n(z)}{B_n}
 =\prod_{i=1}^{n}\frac{z-\rho_i}{1-\rho_i}.
\]
For each root, set $\theta_i=1/(1-\rho_i)$. Because
$\rho_i\le0$, we have $0<\theta_i\le1$, and the corresponding
factor can be written as
\[
 \frac{z-\rho_i}{1-\rho_i}
 =(1-\theta_i)+\theta_i z.
\]
This is the probability generating function of a Bernoulli
random variable $Y_i$, taking the value one with probability
$\theta_i$ and zero otherwise. The root at zero gives
$\theta_i=1$, corresponding to a deterministic variable.
Choose these Bernoulli variables independently. The product
of their generating functions is the generating function of
their sum, so $\mathsf K_n$ has the same distribution as
$Y_1+\cdots+Y_n$.

By independence, the variance of this sum is the sum of
the individual variances. Since
$\theta_i(1-\theta_i)\le1/4$ for each $i$, we obtain
\[
 \Var \mathsf K_n=\sum_{i=1}^{n}\theta_i(1-\theta_i)\le\frac n4.
\]

\medskip\noindent
\emph{Step 3: From concentration to a large rank.}
Let $\kappa_n=\E \mathsf K_n$. Chebyshev's inequality gives
\[
 \Pr\bigl(|\mathsf K_n-\kappa_n|\ge\sqrt n\bigr)
 \le\frac{\Var \mathsf K_n}{n}\le\frac14.
\]
Thus at least $3/4$ of the probability is concentrated
on the integer block counts in the interval of radius
$\sqrt n$ about $\kappa_n$. This interval has length
$2\sqrt n$ and contains at most $2\sqrt n+2$ integers.

Each of these integers has probability at most $M_n/B_n$.
Consequently,
\[
 \frac34\le(2\sqrt n+2)\frac{M_n}{B_n}.
\]
Rearranging gives
\[
 M_n\ge\frac{3B_n}{4(2\sqrt n+2)}
 \ge\frac{3}{16}\frac{B_n}{\sqrt n},
\]
where we used $2\sqrt n+2\le4\sqrt n$. The lemma follows,
for example, with the absolute constant $c=3/16$.
\end{proof}
\subsection{Finite comparison on the inverse-power branch}
For any family $\mathcal F\subseteq\Pi_n^+$ and $t\ge0$, write
\[
 w_{-t}(\mathcal F)=\sum_{P\in\mathcal F}s(P)^{-t}.
\]
Our objective is to compare this total inverse-power weight with the
cardinality $|\mathcal F|$. If every member of the family had atomic
size $\mu_n$, the mean atomic size under the uniform partition
measure, then we would have
\[
 \mu_n^t w_{-t}(\mathcal F)=|\mathcal F|.
\]
The concentration of atomic size around its mean suggests that this
identity should provide a useful approximation. However, a small
number of exceptional partitions need not have a small total weight:
an atom, for instance, has normalized weight $\mu_n^t$.

Fix $0<\varepsilon<1$ and define the exceptional set
\[
 E=\{P\in\Pi_n:|s(P)-\mu_n|>\varepsilon\mu_n\}.
\]
For every partition outside $E$, its atomic size satisfies
\[
 (1-\varepsilon)\mu_n\le s(P)\le(1+\varepsilon)\mu_n.
\]
Introduce the following quantities:
\[
 q=\min\left\{B_n,\frac{B_nv_n}{\varepsilon^2\mu_n^2}\right\},
 \qquad J_n^{\rm tail}=\sum_{k>n/2}S(n,k).
\]
As will be shown below, $q$ is an upper bound on the number of
exceptional partitions, whereas $J_n^{\rm tail}$ counts all
partitions having more than $n/2$ blocks. Put
\[
 a_t=(1-\varepsilon)^{-t},\qquad b_t=(1+\varepsilon)^{-t}.
\]
These quantities bound the normalized individual weights of
nonexceptional partitions from above and below, respectively.
For fixed $t$, both tend to one as $\varepsilon$ tends to zero.
Finally, put
\[
 e_t=q\max\{1,(2\mu_n/n)^t\}+J_n^{\rm tail}\max\{1,\mu_n^t\}.
\]
We shall show that $e_t$ bounds the total normalized inverse-power
weight contributed by exceptional partitions of positive rank.

The following proposition extends the comparison to arbitrary families
by explicitly controlling the number and total weight of exceptional
partitions. The bounds hold for each finite $n$, with no unspecified
asymptotic constants, and uniformly over all families.

\begin{proposition}[Uniform comparison of normalized weight and cardinality]\label{prop:finite}
Fix $n\ge2$, $0<\varepsilon<1$ and $t\ge0$. For every family
$\mathcal F\subseteq\Pi_n^+$, its normalized total inverse-power
weight satisfies
\begin{equation}\label{eq:finite}
 b_t(|\mathcal F|-q)\le\mu_n^t w_{-t}(\mathcal F)\le a_t|\mathcal F|+e_t.
\end{equation}
The quantities $a_t,b_t,q,e_t$ are independent of the choice of
$\mathcal F$. In particular, the inequalities apply to arbitrary
antichains and complete rank levels, including those maximizing
either cardinality or weight.
\end{proposition}
\begin{proof}
\emph{Step 1: Bounding the number of exceptional partitions.}
By Chebyshev's inequality,
\[
 \mathbb P(P\in E)\le\frac{v_n}{\varepsilon^2\mu_n^2}.
\]
Since the uniform distribution on $\Pi_n$ assigns probability $1/B_n$
to each partition, the left-hand side is $|E|/B_n$.
Combining the resulting bound with $|E|\le B_n$ gives
\[
 |E|\le\min\left\{B_n,\frac{B_nv_n}{\varepsilon^2\mu_n^2}\right\}=q.
\]

\medskip\noindent
\emph{Step 2: Controlling the contribution of nonexceptional partitions.}
Decompose $\mathcal F$ into the disjoint subfamilies
\[
 \mathcal F_{\rm reg}=\mathcal F\setminus E,\qquad
 \mathcal F_{\rm exc}=\mathcal F\cap E.
\]
For each $P\in\mathcal F_{\rm reg}$, the definition of $E$ and
the assumption $t\ge0$ give
\[
 b_t\le\left(\frac{\mu_n}{s(P)}\right)^t\le a_t.
\]
Summing over the nonexceptional members of the family yields
\[
 b_t|\mathcal F_{\rm reg}|\le
 \mu_n^t w_{-t}(\mathcal F_{\rm reg})\le a_t|\mathcal F_{\rm reg}|.
\]
Furthermore, since at most $q$ members of $\mathcal F$ are
exceptional, we have
\[
 |\mathcal F_{\rm reg}|\ge|\mathcal F|-q.
\]
The exceptional weights are nonnegative, so discarding them
establishes the required lower bound.

\medskip\noindent
\emph{Step 3: Controlling the contribution of exceptional partitions.}
Write $k(P)=|P|$ for the number of blocks of $P$. Distinguish two
classes of members of $\mathcal F_{\rm exc}$.

\smallskip\noindent
\emph{Case A: Exceptional partitions with at most $n/2$ blocks.}
For each such partition,
\[
 s(P)\ge r(P)=n-k(P)\ge n/2.
\]
Its individual normalized weight thus satisfies
\[
 \mu_n^t s(P)^{-t}\le(2\mu_n/n)^t.
\]
Since there are at most $q$ exceptional partitions, the combined
contribution of this class is bounded above by
\[
 q\max\{1,(2\mu_n/n)^t\}.
\]

\smallskip\noindent
\emph{Case B: Exceptional partitions with more than $n/2$ blocks.}
Since $\mathcal F\subseteq\Pi_n^+$, each such partition has positive
atomic size, so $s(P)\ge1$. Consequently,
\[
 \mu_n^t s(P)^{-t}\le\mu_n^t.
\]
The total number of partitions having more than $n/2$ blocks is
$J_n^{\rm tail}$, which also bounds the cardinality of this class
of exceptional members. Hence their combined contribution is
bounded above by
\[
 J_n^{\rm tail}\max\{1,\mu_n^t\}.
\]
Adding the bounds from Cases A and B proves that
\[
 \mu_n^t w_{-t}(\mathcal F_{\rm exc})\le e_t.
\]
These estimates deliberately allow overcounting to remain simple.

\medskip\noindent
\emph{Step 4: Combining the contributions.}
The normalized total weight of $\mathcal F$ is the sum of its
nonexceptional and exceptional contributions. Using the preceding
estimates and $|\mathcal F_{\rm reg}|\le|\mathcal F|$, we obtain
\[
 \mu_n^t w_{-t}(\mathcal F)\le a_t|\mathcal F|+e_t.
\]
Together with the lower bound established in Step 2, this completes
the proof.
\end{proof}
The proposition provides a comparison of weighted and unweighted
optima, both over antichains and over complete ranks. For the lower
bounds, apply it to an antichain of cardinality $W_n$ and to a rank
of cardinality $M_n$, respectively. For the upper bounds, apply it
to a heaviest antichain and to a heaviest complete rank, whose
cardinalities cannot exceed $W_n$ and $M_n$, respectively. Thus
\begin{align}
 b_t(W_n-q)&\le\mu_n^t H_n(-t)\le a_t W_n+e_t,\label{eq:H}\\
 b_t(M_n-q)&\le\mu_n^t R_n(-t)\le a_t M_n+e_t.\label{eq:R}
\end{align}
The optimizing families are taken separately for weighted and
unweighted objectives; there is no assumption that they coincide.
The bounds are uniform over families, but this alone does not
establish that the error terms are asymptotically negligible for
arbitrarily large exponents. The next subsection addresses the
asymptotic comparison on bounded exponent intervals.
\subsection{Transfer for both signs of the exponent}
\begin{lemma}[Uniform positive moments of normalized size]\label{lem:positive-moments}
For every fixed integer $p\ge1$, the uniform partition measure satisfies $\E[(Z_n/\mu_n)^p]=O_p(1)$ as $n\to\infty$.
Here $O_p(\cdot)$ denotes Landau's asymptotic notation, with the implicit bounding constant allowed to depend on $p$, but not on $n$.
\end{lemma}
\begin{proof}
Write $Z_n=\sum_e X_e$ as in Lemma~\ref{lem:mom}. Expanding the power and taking expectations gives
\[
 \E Z_n^p=\sum_{(e_1,\ldots,e_p)}\E[X_{e_1}\cdots X_{e_p}],
\]
where the sum ranges over ordered $p$-tuples of unordered pairs of labels, allowing repetition.
For a fixed tuple, the graph of its distinct pairs has $m$ edges, $v$ incident vertices and $c$ connected components, with isolated vertices excluded. Requiring every selected pair to lie within a block is equivalent to requiring all vertices of each connected component to lie in a common block. Contracting each component to a single object thus imposes $d=v-c$ identifications. Partitions of the resulting $n-d$ objects correspond bijectively to the partitions satisfying the selected pair constraints: different components may belong to the same block. Hence
\[
 \E[X_{e_1}\cdots X_{e_p}]=\frac{B_{n-d}}{B_n}.
\]
For fixed $p$, there are only finitely many graph patterns, including the ordering and repetition of edges, since each involves at most $2p$ vertices. A pattern on $v$ vertices admits at most
\[
 n^{\underline v}=\frac{n!}{(n-v)!}\le n^v
\]
labelled realizations for $n\ge v$, in the falling-factorial notation introduced in Proposition~\ref{prop:factorial}. By \eqref{eq:ratio}, for fixed $d$,
\[
 \frac{B_{n-d}}{B_n}=\prod_{j=0}^{d-1}\frac{B_{n-j-1}}{B_{n-j}}=O_p((r_n/n)^d).
\]
Indeed, each factor is asymptotic to $r_n/n$. Each component contains at least one edge, and a connected component on $v_i$ vertices has at least $v_i-1$ edges. Thus $c\le m\le p$ and $d=v-c\le m\le p$. Combining the count of labelled realizations with the probability bound, each pattern contributes at most
\[
 O_p(n^v(r_n/n)^d)=O_p(n^c r_n^d)=O_p((nr_n)^p).
\]
Summing over the finitely many patterns gives $\E Z_n^p=O_p((nr_n)^p)$. Since $\mu_n\sim nr_n/2$ by Lemma~\ref{lem:var}, division by $\mu_n^p$ proves the assertion.
\end{proof}

\begin{theorem}[Uniform signed-exponent transfer]\label{thm:transfer}
For every fixed $b<\infty$, uniformly for $|\beta|\le b$,
\begin{align*}
 H_n(\beta)&=(1+o(1))\left(\frac{nr_n}{2}\right)^\beta W_n,\\
 R_n(\beta)&=(1+o(1))\left(\frac{nr_n}{2}\right)^\beta M_n,\\
 \frac{H_n(\beta)/R_n(\beta)}{W_n/M_n}&\longrightarrow1.
\end{align*}
Moreover every heaviest antichain $\mathcal A$ in this exponent range satisfies $|\mathcal A|/W_n\to1$, uniformly over the choices of optima and exponents.
\end{theorem}
\begin{proof}
For fixed $0<\varepsilon<1$, let $E$ be the exceptional set in Proposition~\ref{prop:finite}. Lemma~\ref{lem:var} gives $|E|\le q=O(B_n/(n\varepsilon^2))$. For $\beta=-t\in[-b,0]$, the exceptional contribution to the normalized weight $\mu_n^{-\beta} w_\beta$ is at most $e_t$ of that proposition. Its first term is $O_b(q(1+r_n)^b)$. For the second, the bound
\[
 J_n^{\rm tail}\le n2^n n^{n/2}
\]
follows from $S(n,k)\le\binom nk k^{n-k}$, by choosing one representative from each block and assigning all other labels to representatives. On the other hand, Dobi\'nski's formula, with the single summand at $\lfloor n/\log n\rfloor$, gives $\log B_n\ge n\log n-n\log\log n-O(n)$. As $\mu_n\le N$, Lemma~\ref{lem:rank} implies $J_n^{\rm tail}\max(1,\mu_n^b)=o(M_n)$. Also
\[
 q(1+r_n)^b/M_n=O_b\bigl((1+r_n)^b/(\varepsilon^2\sqrt n)\bigr)=o(1).
\]
Thus the entire exceptional contribution is $o(M_n)$ uniformly on the inverse branch.

For $0\le\beta\le b$, put $X=Z_n/\mu_n$. On partitions of positive rank $X^\beta\le 1+X^b$. Choose an integer $p\ge\max(1,4b)$. By Lemma~\ref{lem:positive-moments}, $\E[(1+X^b)^4]=O_b(1)$, since $X^{4b}\le 1+X^p$. H\"older's inequality and Chebyshev's bound give the normalized exceptional contribution
\[
 \sum_{P\in E\cap\Pi_n^+}(s(P)/\mu_n)^\beta
 \le B_n\,O_b(1)\,\mathbb P(E)^{3/4}
 =O_{b,\varepsilon}(B_n n^{-3/4})=o(M_n).
\]
The last step again uses Lemma~\ref{lem:rank}. This argument includes the positive branch without requiring a local limit law for size.

On the complement of $E$, the normalized individual weights lie between $c_b(\varepsilon)$ and $C_b(\varepsilon)$, positive constants tending to one as $\varepsilon\downarrow0$, uniformly for $|\beta|\le b$. Consequently, for every family $\mathcal F\subseteq\Pi_n^+$,
\begin{equation}\label{eq:uniform-family}
 c_b(\varepsilon)(|\mathcal F|-q)\le
 \mu_n^{-\beta}w_\beta(\mathcal F)\le C_b(\varepsilon)|\mathcal F|+o(M_n),
\end{equation}
with a uniform upper error for fixed $\varepsilon$. Optimize over antichains and separately over ranks; divide by $W_n\ge M_n$ or $M_n$, let $n\to\infty$ and then $\varepsilon\downarrow0$. This gives the two equivalences with $\mu_n^\beta$ in place of $(nr_n/2)^\beta$. Lemma~\ref{lem:var} and boundedness of the exponents allow the replacement. For a heaviest antichain apply the upper estimate directly and use $|\mathcal A|\le W_n$. This gives the asserted cardinality comparison uniformly.
\end{proof}

\begin{corollary}[Weighted Sperner failure and necessary bending]\label{cor:weighted-asymptotic}
For every fixed $b<\infty$, uniformly on $|\beta|\le b$, the relative weighted defect $\Delta_n(\beta)/R_n(\beta)$ tends to infinity. Every heaviest antichain eventually has cardinality exceeding $M_n$ and has divergent weighted rank variance. More quantitatively, with $\alpha=(2-e\log2)/4$,
\[
 \boxed{\mathfrak B_{\min}(n,\beta)\ge n^{2\alpha-o(1)}\qquad(|\beta|\le b).}
\]
Every heaviest antichain occupies at least $n^{\alpha-o(1)}$ ordinary ranks.
\end{corollary}
\begin{proof}
\emph{Step 1: Transferring the classical unweighted asymptotic estimate.}
Recall that $W_n$ denotes the ordinary width of $\Pi_n$,
whereas $M_n$ denotes its largest rank cardinality.
The classical results of Canfield and Harper \cite{CH} give
\[
 \frac{W_n}{M_n}>n^{1/35}
\]
for all sufficiently large $n$. Canfield's sharper asymptotic
order \cite{C98} gives
\[
 \frac{W_n}{M_n}=n^{\alpha+o(1)},
 \qquad \alpha=\frac{2-e\log2}{4}>0.
\]
Fix a finite $b\ge0$. By the uniform signed-exponent transfer
theorem (Theorem~\ref{thm:transfer}),
\[
 \frac{H_n(\beta)}{R_n(\beta)}=(1+o(1))\frac{W_n}{M_n}
\]
uniformly for $|\beta|\le b$.
Combining these estimates yields
\[
 \frac{H_n(\beta)}{R_n(\beta)}=n^{\alpha+o(1)}.
\]
Since $\alpha>0$, this ratio tends to infinity uniformly
over the prescribed exponent interval.

\medskip\noindent
\emph{Step 2: Divergence of the relative weighted defect.}
By definition, $\Delta_n(\beta)=H_n(\beta)-R_n(\beta)$.
Dividing by $R_n(\beta)>0$, we obtain
\[
 \frac{\Delta_n(\beta)}{R_n(\beta)}
 =\frac{H_n(\beta)}{R_n(\beta)}-1.
\]
The ratio on the right-hand side diverges by Step~1.
Consequently,
\[
 \frac{\Delta_n(\beta)}{R_n(\beta)}\longrightarrow\infty
\]
uniformly for $|\beta|\le b$. In particular, for all sufficiently
large $n$, no complete ordinary rank can be a heaviest antichain.

\medskip\noindent
\emph{Step 3: Cardinality of heaviest antichains.}
Let $\mathcal A$ be an arbitrary heaviest antichain at exponent
$\beta$. Theorem~\ref{thm:transfer} also establishes that
\[
 \frac{|\mathcal A|}{W_n}=1+o(1),
\]
uniformly over the choices of heaviest antichains and exponents
under consideration. Therefore,
\[
 \frac{|\mathcal A|}{M_n}
 =\frac{|\mathcal A|}{W_n}\frac{W_n}{M_n}.
\]
Using the classical estimate for $W_n/M_n$, we obtain
\[
 \frac{|\mathcal A|}{M_n}=n^{\alpha+o(1)}.
\]
Since $\alpha>0$, this ratio also tends to infinity.
In particular, $|\mathcal A|>M_n$ for all sufficiently large
$n$, uniformly over all heaviest antichains and all $|\beta|\le b$.

\medskip\noindent
\emph{Step 4: Quantitative lower bounds on bending and the number of occupied ranks.}
By the universal weighted dispersion bound
(Theorem~\ref{thm:weighted-dispersion}), every heaviest antichain
$\mathcal A$ satisfies
\[
 \mathfrak B_\beta(\mathcal A)
 \ge\frac{(H_n(\beta)/R_n(\beta))^2-1}{12}.
\]
Taking the minimum over all heaviest antichains gives
\[
 \mathfrak B_{\min}(n,\beta)
 \ge\frac{(H_n(\beta)/R_n(\beta))^2-1}{12}.
\]
Substituting the asymptotic estimate obtained in Step~1 yields
\[
 \mathfrak B_{\min}(n,\beta)
 \ge\frac{n^{2\alpha+o(1)}-1}{12}.
\]
Since $\alpha>0$, the subtraction of one is asymptotically
negligible, and the constant factor $1/12$ can be absorbed
into the vanishing correction to the exponent. Hence
\[
 \mathfrak B_{\min}(n,\beta)\ge n^{2\alpha-o(1)}.
\]
In particular, even the least bent heaviest antichain has
divergent weighted rank variance.

Finally, let $d(\mathcal A)$ denote the number of ordinary rank
levels occupied by $\mathcal A$. The first assertion of
Theorem~\ref{thm:weighted-dispersion} gives
\[
 d(\mathcal A)\ge\left\lceil\frac{H_n(\beta)}{R_n(\beta)}\right\rceil.
\]
Applying Step~1 once more, we obtain
\[
 d(\mathcal A)\ge n^{\alpha-o(1)}.
\]
All these estimates are uniform for $|\beta|\le b$ and over
the choices of heaviest antichains.
\end{proof}
This conclusion holds for every fixed signed exponent, not merely for inverse powers. It does not assert uniformity on growing intervals of exponents. Sharper partition-specific dispersion estimates would require additional control of rank intervals. The exact value of $C(\beta)=\min\{n\ge2:\Delta_n(\beta)>0\}$ is not determined; the corollary shows finiteness for every fixed real $\beta$.

\section{Atomic takeover and the final rank transition}\label{sec:takeover}
On the inverse-power branch, increasing the magnitude of the negative
exponent penalizes partitions of larger atomic size, while the weight
of each atom remains equal to one. We call atomic takeover the
transition at which the complete atomic level becomes optimal,
distinguishing optimality among complete ordinary ranks from
optimality among all antichains.

\subsection{Exact finite takeover criteria}
For the remainder of this section and Section~\ref{sec:displacement}, use the inverse parameter $t=-\beta\ge0$ and the shorthand
\[
 h_n(t)=H_n(-t),\quad q_n(t)=R_n(-t),\quad q_{n,j}(t)=R_{n,j}(-t).
\]
The atomic level consists of the $N=\binom n2$ partitions of rank one. Each has atomic size one, so the total weight of that level is $N$ at every inverse-power exponent. Our question is how large $t$ must be before the atoms become optimal. There are two versions of this question: comparison with all complete ordinary ranks, and comparison with all antichains, including those occupying several ranks. Define the corresponding inverse-power takeover exponents:
\[
 a_n=\inf\{t\ge0:q_n(t)=N\},\qquad
 b_n=\inf\{t\ge0:h_n(t)=N\}.
\]
In words, $a_n$ is the \emph{rank-envelope atomic takeover threshold}:
the smallest nonnegative inverse-power exponent at which the complete
atomic level has total weight at least as large as that of every other
complete ordinary rank. The quantity $b_n$ is the
\emph{unrestricted atomic takeover threshold}: the smallest
nonnegative inverse-power exponent at which the complete atomic
level has total weight at least as large as that of every antichain,
including those occupying multiple ranks.

Every complete rank is an antichain, so $h_n(t)\ge q_n(t)\ge N$. In particular, if the atoms maximize weight among all antichains they also maximize among complete ranks, and therefore $a_n\le b_n$. These are distinct from the first and permanent weighted Sperner restoration exponents, defined in Section~\ref{sec:thresholds}: restoration requires some complete rank to be optimal, not necessarily rank one.

Throughout this section, a nonatom means a partition in $\Pi_n^+$ of rank at least two. For a partition $P$, write $I(P)$ for its atomic support (the set $A(P)$ of Section~\ref{sec:geometry}). Thus $|I(P)|=s(P)$. For an antichain $\mathcal B$ consisting of partitions of rank at least two, let
\[
 U(\mathcal B)=\bigcup_{P\in\mathcal B}I(P).
\]
To insert $\mathcal B$ into the atomic level, one must remove precisely the atoms in this union, and each atom in the union is counted only once, even if it lies below several members of $\mathcal B$. For example, in $\Pi_4$ inserting $P=123|4$ requires removing the atoms corresponding to pairs $12,13,23$ (write $a_{ij}$ for the atom with doubleton $\{i,j\}$). The atoms $a_{14},a_{24},a_{34}$ can all remain. The resulting antichain has weight $3+3^{-t}$, compared with the original weight $6$. The following proposition generalizes this comparison.
\begin{proposition}[Atomic replacement criterion]\label{prop:replace}
The atomic level is optimal at exponent $t$ if and only if every
nonempty nonatom antichain $\mathcal B$ satisfies
\[
 \sum_{P\in\mathcal B}s(P)^{-t}\le |U(\mathcal B)|.
\]
It is uniquely optimal if and only if all these inequalities are strict.
\end{proposition}
\begin{proof}
An atom and a partition of rank at least two are comparable if and only if the atom lies below the partition. Indeed the opposite inequality would contradict their ranks. Thus an antichain whose elements of rank at least two are exactly $\mathcal B$ cannot contain any atom in $U(\mathcal B)$. Conversely, every atom outside that union is incomparable with every member of $\mathcal B$, and distinct atoms are mutually incomparable. All these remaining atoms may therefore be included simultaneously.

Since each atom has weight one, the largest possible weight for this fixed choice of $\mathcal B$ is
\[
 N-|U(\mathcal B)|+\sum_{P\in\mathcal B}s(P)^{-t}.
\]
The difference from the weight $N$ of the atomic level is the weight of the inserted partitions minus the number of removed atoms. Consequently no such replacement improves on the atomic level precisely when the inequality in the proposition holds for every nonempty $\mathcal B$. Equality for any such family gives a distinct antichain of weight $N$, whereas strict inequality excludes every antichain containing a partition of rank at least two. Finally, among antichains consisting solely of atoms, the complete atomic level is the unique one of weight $N$.
\end{proof}
\begin{corollary}[Finite threshold and uniqueness]\label{cor:threshold}
Both infima are attained and their optimality regions are closed rays.
For $t>b_n$ the atomic level is uniquely optimal among unrestricted
antichains; for $t>a_n$ it is uniquely optimal among full ranks.
If $b_n>0$, a distinct unrestricted antichain ties at $b_n$; if $a_n>0$,
a distinct full rank ties at $a_n$.
\end{corollary}
\begin{proof}
For each nonempty antichain $\mathcal B$ of partitions of rank at least two, put
\[
 f_{\mathcal B}(t)=\sum_{P\in\mathcal B}s(P)^{-t}.
\]
Every summand is continuous, strictly decreasing and tends to zero as $t\to\infty$, because $s(P)\ge r(P)\ge2$. Also $|U(\mathcal B)|\ge1$. The set of nonnegative $t$ for which $f_{\mathcal B}(t)\le |U(\mathcal B)|$ is therefore a nonempty closed ray, possibly starting at zero. The inequality is strict at every point beyond its initial endpoint. Intersect these finitely many rays over all such $\mathcal B$. By Proposition~\ref{prop:replace}, the intersection is the set of exponents for which the atomic level is optimal among all antichains. Its initial endpoint is $b_n$. If this endpoint is positive, at least one of the inequalities is an equality there; otherwise continuity and finiteness would permit a small decrease in $t$, contrary to minimality. The corresponding replacement is a distinct optimal antichain. Beyond $b_n$ all inequalities are strict, giving uniqueness.

For the rank comparison, apply the same reasoning to the finitely many complete rank levels above the atomic level, comparing each of their total weights directly with $N$. The intersection of their optimality rays has initial endpoint $a_n$, with a competing rank at a positive endpoint and strict inequality beyond it. For $n=2$ the atomic level is the only positive rank, and both endpoints are zero.
\end{proof}
\begin{proposition}[Uniform atomic charging]\label{prop:charge}
Define the total nonatom weight
\[ V_n(t)=\sum_{P:r(P)\ge2}s(P)^{-t}. \]
If $V_n(t)\le N$,
then the atomic level is optimal. If $V_n(t)<N$, it is uniquely
optimal. In particular $b_n$ is bounded above by the first exponent
at which $V_n(t)\le N$.
\end{proposition}
\begin{proof}
We can obtain a sufficient condition for atomic optimality without enumerating antichains. Imagine distributing the weight of every partition $P$ of rank at least two equally among the atoms below it. Each of its $s(P)$ atoms receives a contribution $s(P)^{-t-1}$. The total contribution received by an atom $a$ is therefore
\[
 C_a(t)=\sum_{\substack{P\in\Pi_n^+\\r(P)\ge2,\ a\le P}}s(P)^{-t-1}.
\]
The weight of a partition and the relation $a\le P$ are invariant under relabelling. Since any atom can be carried to any other by a permutation of $[n]$, all the quantities $C_a(t)$ are equal. Summing them over the $N$ atoms counts each partition's weight exactly once; their sum is $V_n(t)$. It follows that $C_a(t)=V_n(t)/N$ for every atom.

Now restrict the distribution to the members of an antichain $\mathcal B$ of partitions of rank at least two. Its entire weight is distributed among the atoms of $U(\mathcal B)$, and each of these receives at most its contribution from all partitions. Thus
\[
 \sum_{P\in\mathcal B}s(P)^{-t}\le |U(\mathcal B)|\frac{V_n(t)}N.
\]
When $V_n(t)\le N$, this is exactly the sufficient comparison needed in Proposition~\ref{prop:replace}. When $V_n(t)<N$ and $\mathcal B$ is nonempty, its right-hand side is strictly smaller than $|U(\mathcal B)|$. The strict replacement criterion then gives unique atomic optimality. The upper bound on $b_n$ follows from its definition.
\end{proof}
For instance $V_n(t)\le (B_n-1-N)2^{-t}$, where $B_n=|\Pi_n|$.
This gives the elementary upper bound
$b_n\le \log_2\max\{1,(B_n-1-N)/N\}$. Exact $V_n$ values can be computed from the size-refined coefficients of Section~\ref{sec:enumeration} without flows.
The criterion is sufficient, not necessary.
\subsection{Counting and size bounds}
Throughout the asymptotic analysis logarithms are natural. Put
$L=\log n$, $\ell=\log L$. We use only elementary counting bounds and
Stirling's factorial estimate
\[
\log m!=m\log m-m+O(\log(m+1)).
\]
\begin{lemma}[Bounds within a rank]\label{lem:counts}
For partitions with $k=n-j$ blocks,
\[
 s(P)\ge \max\left\{j,\frac{n(n-k)}{2k}\right\},\qquad
 S(n,k)\le \frac{k^n}{k!},\qquad
 S(n,n-j)\le\binom Nj.
\]
\end{lemma}
\begin{proof}
For a block of size $d$, the inequality $\binom d2\ge d-1$ holds for every integer $d\ge1$. Summation over the $k$ blocks gives $s(P)\ge n-k=j$. Also, by Cauchy--Schwarz,
\[
 \sum_{B\in P}|B|^2\ge\frac{n^2}{k}.
\]
Using the atomic size formula, we obtain the second size bound:
\[
 s(P)=\frac12\left(\sum_{B\in P}|B|^2-n\right)\ge\frac{n(n-k)}{2k}.
\]

To bound the number of partitions into $k$ blocks, give the blocks distinct labels from $[k]$. Every such labelling defines a surjective map from $[n]$ to $[k]$, and each partition gives exactly $k!$ different maps. There are at most $k^n$ maps in total. Dividing by $k!$ proves the second inequality.

For the last inequality, represent a partition by a graph on the original labels $[n]$, not by a graph whose vertices are partitions. Within each block $B$ choose a spanning tree on its $|B|$ labels (no edge is needed in a singleton). The union of these trees has exactly $\sum_{B\in P}(|B|-1)=j$ edges, and its connected components are precisely the blocks of $P$. The corresponding $j$ distinct atoms have join $P$, by the atomic representation of Section~\ref{sec:geometry}. Thus every rank-$j$ partition is the join of at least one $j$-element subset of the $N$ atoms. Different subsets may have the same join, so the number of possible partitions is at most $\binom Nj$.
\end{proof}
The exact minimum and maximum sizes are $s_{\min}(n,j)=E(n,n-j)$ and $s_{\max}(n,j)=\binom{j+1}2$, by Theorem~\ref{thm:extremal}. The minimum increases strictly with $j$ by Corollary~\ref{cor:contrast}.
\subsection{The critical asymptotic window}
For a fixed real number $c$, define
\begin{equation}\label{eq:window}
 t_n(c)=n\left(1-\frac{2\ell}{L}+\frac cL\right),
 \qquad c_* =3\log 2-2.
\end{equation}
For all sufficiently large $n$ this exponent is nonnegative. The purpose of introducing $t_n(c)$ is to resolve the transition on the scale $n/\log n$: changing the fixed parameter $c$ changes the exponent by a multiple of that scale. To identify which rank competes with the atoms, we shall compare the logarithms of rank weights divided by $n$. Let $x=kL/n$ be the rescaled number of blocks and set
\[
 \phi(x)=2\log x-x+\log 2\qquad(x>0).
\]
Its unique maximum is attained at $x=2$, with value $c_*$, since
$\phi'(x)=2/x-1$ and $\phi''(x)=-2/x^2$.
To establish an asymptotic upper bound on the atomic takeover exponents,
we estimate the total inverse-power weight of all nonatom partitions
in the critical window. At the same time, we identify the range of
ordinary ranks that can still compete with the atomic level near the
final transition. The following lemma supplies both estimates.

\begin{lemma}[Atomic takeover: upper bound and localization of competing ranks]\label{lem:upper}
For fixed $c$, on every compact subinterval of $0<x<\infty$, uniformly
in the allowed integers $k$ with $x=kL/n$,
\[
 \frac1n\log q_{n,n-k}(t_n(c))\le \phi(x)-c+o(1).
\]
Moreover,
\[
 \limsup_{n\to\infty}\frac1n\log
 \sum_{1\le k\le n/2}q_{n,n-k}(t_n(c))\le c_*-c.
\]
If the sum is restricted to $|x-2|\ge\eta$ for a fixed $\eta>0$,
the upper bound is at most
$\sup_{x>0:\,|x-2|\ge\eta}\phi(x)-c<c_*-c$.
All nonatom ranks with $k>n/2$ have combined weight at most
$\exp(-n\log 2+o(n))$.
\end{lemma}
\begin{proof}
\emph{Ranks with at most $n/2$ blocks.}
For a rank with $k$ blocks, the number of summands in its total weight is $S(n,k)$, and each partition has atomic size at least $n(n-k)/(2k)$ by Lemma~\ref{lem:counts}. Since $t_n(c)\ge0$, that lower bound on size yields an upper bound on each inverse-power weight. The counting bound in the same lemma, together with $\log k!\ge k\log k-k$, gives
\[
 q_{n,n-k}(t_n(c))\le\frac{k^n}{k!}\left(\frac{n(n-k)}{2k}\right)^{-t_n(c)}.
\]
Introduce the scalar $\gamma_n=t_n(c)/n$. Taking logarithms and dividing by $n$ yields
\[
 \frac1n\log q_{n,n-k}(t_n(c))\le U_n(x),
\]
where $U_n(x)$ is the following upper bound, expressed in terms of $x=kL/n$. For clarity we first write it in terms of $k$:
\[
 U_n(x)=\log k-\frac{k\log k-k}{n}-\gamma_n\log\frac{n(n-k)}{2k}.
\]
To expand this expression, use $k=nx/L$ and the identities
\[
 \log k=L-\ell+\log x,
\]
\[
 \log\frac{n(n-k)}{2k}=L+\ell-\log(2x)+\log(1-x/L).
\]
Collecting the terms independent of $x$ gives
\[
 U_n(x)=(1-\gamma_n)L-(1+\gamma_n)\ell+\Psi_n(x),
\]
where, with $D_n(x)=1-(\ell-\log x+1)/L$,
\[
 \Psi_n(x)=(1+\gamma_n)\log x-xD_n(x)+\gamma_n\log2-\gamma_n\log(1-x/L).
\]
We have $\gamma_n=1-(2\ell-c)/L$ by definition. Thus
\[
 (1-\gamma_n)L-(1+\gamma_n)\ell=-c+\frac{(2\ell-c)\ell}{L}=-c+o(1).
\]
On any fixed compact interval of positive $x$, $\gamma_n\to1$, $D_n(x)\to1$ and $\log(1-x/L)\to0$, uniformly. Hence $\Psi_n(x)\to\phi(x)$ uniformly there. This proves the first assertion.

\emph{Control outside compact intervals.}
The range of $x$ with $k\le n/2$ is not fixed: its endpoints are $L/n$ and $L/2$. Compact convergence alone does not control the maximum on this growing range. We therefore give uniform upper bounds for its two tails. As $n\to\infty$, the term $(1-\gamma_n)L-(1+\gamma_n)\ell$ remains bounded. So do $\gamma_n\log2$ and $-\gamma_n\log(1-x/L)$, since $x/L\le1/2$.

For $0<x\le1$, we have $(-k\log k+k)/n\le1/n$ for $k\ge1$. For sufficiently large $n$, $1+\gamma_n\ge3/2$; since $\log x\le0$, it follows that $(1+\gamma_n)\log x\le(3/2)\log x$. Thus, for a constant $C$ independent of $n$ and $x$,
\[
 U_n(x)\le C+\tfrac32\log x\qquad(0<x\le1).
\]
For $1\le x\le L/2$, the inequality $\log k\ge L-\ell$ gives
\[
 \frac{-k\log k+k}{n}\le-\frac{x}{L}(L-\ell-1)\le-x/2
\]
for large $n$. Since $1+\gamma_n\le3$, we likewise obtain
\[
 U_n(x)\le C+3\log x-x/2\qquad(1\le x\le L/2).
\]
The first upper bound tends to minus infinity as $x\downarrow0$, and the second tends to minus infinity as $x\to\infty$. Consequently, for any prescribed finite upper threshold, we can choose a compact interval with positive endpoints outside which both bounds lie below that threshold, uniformly for large $n$.

On the interval we use the already proved uniform convergence. Since $\phi$ has maximum $c_*$, the limit superior of the maximum of $U_n$ over the whole allowed range is at most $c_*-c$. If $|x-2|\ge\eta$, the same argument gives at most $\sup_{x>0:\,|x-2|\ge\eta}\phi(x)-c$. This is strictly smaller, because $2$ is the unique maximizer and $\phi$ tends to minus infinity at both ends of its domain. In either case the sum of rank weights contains at most $n$ terms. Its logarithm is at most the maximum log weight plus $\log n$, and $\log n/n\to0$. This proves both asserted bounds on sums for $k\le n/2$.

\emph{Ranks with more than $n/2$ blocks.}
These ranks have $j=n-k<n/2$. We exclude rank one, whose weight is always $N$, and the finest partition, which is not in the domain of the weights. For the remaining ranks, $j\ge2$. Split them into two ranges at $n/L^2$.

If $2\le j\le n/L^2$, Lemma~\ref{lem:counts} bounds the number of partitions in each rank by $\binom Nj\le N^j\le N^{n/L^2}$. There are at most $n$ ranks, and every partition has size at least two. Hence their combined weight is at most $nN^{n/L^2}2^{-t_n(c)}$. Its logarithm is bounded above by
\[
 \log n+\frac{n}{L^2}\log N-t_n(c)\log2=-n\log2+o(n),
\]
since $\log N=O(L)$ and $t_n(c)/n\to1$.

If $n/L^2<j<n/2$, use $\binom Nj\le(eN/j)^j$. The function $j\log(eN/j)$ is increasing for $0<j<N$, since its derivative is $\log(N/j)>0$. Evaluating at $n/2$ therefore bounds the logarithm of the number of partitions in each rank by $(n/2)\log(e(n-1))$. Meanwhile $s(P)\ge j>n/L^2$, so the logarithm of each weight is at most $-t_n(c)(L-2\ell)$. Summing at most $n$ ranks, the logarithm of their combined weight is bounded above by
\[
 \log n+\frac n2\log(e(n-1))-t_n(c)(L-2\ell)=-\tfrac12 nL+O(n\ell).
\]
Here the first large term is $nL/2+O(n)$ and the negative term is $-nL+O(n\ell)$. This latter range has weight negligible compared with the upper bound for the first range, and adding the two bounds gives at most $\exp(-n\log2+o(n))$, as required.
\end{proof}
The significance of these bounds for atomic takeover is twofold.
For $c>c_*$, the total nonatom weight tends to zero, guaranteeing
eventual unrestricted atomic optimality. Moreover, near the critical
value $c_*$, ranks whose rescaled block count remains separated from
two cannot compete with the atomic level. These conclusions will
provide, respectively, the upper bound on both takeover exponents
and the localization of the final competing ranks.

\begin{lemma}[Matching orbit lower bound]\label{lem:lower}
For fixed $c$, there exists a single orbit antichain $\mathcal O_n$,
with $|P|\sim 2n/L$ for its members, such that
\[
 \frac1n\log w_{-t_n(c)}(\mathcal O_n)=c_*-c+o(1).
\]
\end{lemma}
\begin{proof}
The preceding lemma identifies $x=2$ as the most favorable rescaled block count. We now construct a single type whose weight attains the corresponding exponential rate. Choose blocks of nearly equal size, with
\[
 d=\lfloor L/2\rfloor,\qquad m=\lfloor n/d\rfloor,\qquad v=n-md.
\]
For sufficiently large $n$, $d\ge2$ and $0\le v<d$. Let $\mathcal O_n$ consist of all partitions with $m$ blocks of size $d$ and, if $v>0$, one additional block of size $v$. All these partitions have the same ordinary rank, since their number of blocks is fixed. The number of blocks is $m$ or $m+1$, and $m\sim2n/L$. In particular $\mathcal O_n$ is an antichain. Every partition in it has the same atomic size, so its total weight is the product of its cardinality and its individual weight.

The multiplicity formula (\ref{eq:multiplicity}) gives the cardinality
\[
 \omega_n=\frac{n!}{(d!)^m m!v!},
\]
with $0!=1$ when $v=0$. The factor $m!$ accounts for the indistinguishability of the $m$ blocks of size $d$; the residual block, when present, has a different size. To estimate this cardinality apply Stirling's formula to all factorials. Since $md=n-v$, the terms linear in $n$, $md$ and $v$ cancel. The error from the residual block is at most $O(d\log d)$, the sum of the errors from the $m$ equal blocks is $O(m\log(d+1))$, and the remaining linear term $m$ and logarithmic errors are all $o(n)$. We obtain
\[
 \log\omega_n=nL-n\log d-m\log m+o(n).
\]
Now $d\sim L/2$, so $\log d=\ell-\log 2+o(1)$. Also $m\sim2n/L$ and $\log m\sim L$, so $m\log m/n\to2$. Substitution gives
\[
 \log\omega_n=nL-n\ell+n\log 2-2n+o(n).
\]

The common atomic size of the partitions is
\[
 s_n=m\binom d2+\binom v2.
\]
Because $md=n-O(L)$, $d\sim L/2$ and the residual term is $O(L^2)$, we have $s_n\sim nL/4$. Equivalently, $\log s_n=L+\ell-\log4+o(1)$. Multiplying by the expression for $t_n(c)$ in \eqref{eq:window} and using $\ell^2/L\to0$ gives
\[
 t_n(c)\log s_n=n(L-\ell-\log4+c)+o(n).
\]
The log weight of the antichain is $\log\omega_n-t_n(c)\log s_n$. Subtracting these two estimates and dividing by $n$ yields $\log2+\log4-2-c+o(1)=c_*-c+o(1)$, as claimed.
\end{proof}
\subsection{Takeover asymptotics and the final rank transition}
\begin{theorem}[Three-term takeover asymptotics]\label{thm:take}
Both thresholds satisfy
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 a_n,\ b_n=n-\frac{2n\log\log n}{\log n}
 +\frac{(3\log 2-2)n}{\log n}
 +o\left(\frac n{\log n}\right).}
\end{equation}
Here the notation means that the displayed expansion holds separately
for each of $a_n$ and $b_n$.
\end{theorem}
\begin{proof}
The two preceding lemmas give estimates on opposite sides of the transition. Fix $\epsilon>0$. At the exponent $t_n(c_*-\epsilon)$, the orbit of Lemma~\ref{lem:lower} has weight $\exp(\epsilon n+o(n))$. For large $n$ this exceeds $N=\binom n2$, whose logarithm is only $O(\log n)$. The complete rank containing that orbit has at least as much weight. Thus at this exponent the atomic level does not maximize even among ranks. By Corollary~\ref{cor:threshold}, $a_n>t_n(c_*-\epsilon)$.

At the exponent $t_n(c_*+\epsilon)$, Lemma~\ref{lem:upper} bounds the total weight of all ranks with $k\le n/2$ by $\exp(-\epsilon n+o(n))$ (or by an exponential bound with any strictly smaller decay rate). The combined weight of the remaining nonatom rank levels tends to zero as well. In particular $V_n(t_n(c_*+\epsilon))<N$ for large $n$. Proposition~\ref{prop:charge} now guarantees atomic optimality among \emph{all} antichains, so $b_n\le t_n(c_*+\epsilon)$.

Combining these estimates with $a_n\le b_n$ gives
\[
 t_n(c_*-\epsilon)<a_n\le b_n\le t_n(c_*+\epsilon).
\]
By \eqref{eq:window}, the two outer bounds differ from $t_n(c_*)$ by $\epsilon n/L$ in opposite directions. Since $\epsilon>0$ was arbitrary, both $a_n$ and $b_n$ differ from $t_n(c_*)$ by $o(n/L)$. This is exactly expansion \eqref{eq:main}.
\end{proof}
In particular, both exponents are asymptotic to $n$. The deficit from
$n$ is asymptotic to $2n\log\log n/\log n$, with the next term now
identified. No extrapolation from small $n$ data is involved.
\begin{theorem}[Localization of the final competing ranks]\label{thm:jump}
For every fixed $\eta>0$, for all sufficiently large $n$, any nonatom
full rank tied with the atomic rank at $a_n$ has block count $k$ satisfying
\[
 \left|\frac{k\log n}{n}-2\right|<\eta.
\]
The same bound holds for every maximizing rank at exponents immediately
below $a_n$. In particular the final transition of the rank envelope is
from a rank $j=n-(2+o(1))n/\log n$ to rank $1$, skipping $n-o(n)$
intermediate ordinary ranks at that transition.
\end{theorem}
\begin{proof}
Fix $\eta>0$. Define the positive gap
\[
 g=c_*-\sup_{x>0:\,|x-2|\ge\eta}\phi(x)>0.
\]
The strict positivity follows from the unique maximum of $\phi$ and its decay at both ends of the positive real axis. Call a rank of rank at least two excluded when $|kL/n-2|\ge\eta$. We will show that no excluded rank can compete with the atoms near the final transition.

Apply Lemma~\ref{lem:upper} at $t=t_n(c_*-g/2)$. The limit superior of $n^{-1}$ times the log total weight of the excluded ranks with at most $n/2$ blocks is at most
\[
 (c_*-g)-(c_*-g/2)=-g/2.
\]
The ranks with more than $n/2$ blocks, other than the atoms and the finest partition, also have exponentially small total weight by that lemma. Every individual weight in a rank of rank at least two decreases with the exponent, so both upper bounds remain valid for every larger exponent. Theorem~\ref{thm:take} places $a_n$ strictly above $t_n(c_*-g/2)$ for large $n$. In particular $a_n>0$. At $a_n$ the atomic level ties with some other complete rank by Corollary~\ref{cor:threshold}. Such a rank cannot be excluded: its weight must be $N$, not exponentially small. The same argument applies to every maximizing rank at exponents just below $a_n$, where the maximum rank weight exceeds $N$.

For each fixed $n$, any two distinct positive ranks have different minimum atomic sizes by Lemma~\ref{lem:counts} and the discussion following it. If $i<j$, the ratio of their weights satisfies
\[
 0<\frac{q_{n,j}(t)}{q_{n,i}(t)}\le S(n,n-j)\left(\frac{s_{\min}(n,i)}{s_{\min}(n,j)}\right)^t.
\]
Indeed one may retain a minimum-size summand in the denominator and bound all summands in the numerator by its largest individual weight. The ratio tends to zero as $t\to\infty$. Consequently the difference of the two rank-weight functions is not identically zero. It is real analytic (a finite sum of exponentials); its zeros are isolated, including any zero at $a_n$. There are finitely many rank pairs, so some left neighborhood of $a_n$ contains no equality between distinct rank weights. Throughout that neighborhood a single rank uniquely maximizes: it could not change without an equality by continuity. Above $a_n$, rank one uniquely maximizes by Corollary~\ref{cor:threshold}.

As $\eta$ can be arbitrarily small, the last competing rank has $k=(2+o(1))n/L$ blocks. Its ordinary rank is $j=n-k$, giving the asserted jump to rank one and the number of ordinary ranks skipped at this transition.
\end{proof}
This concerns ranks skipped \emph{at the final transition}; it does not
assert that none of them was visited earlier. In particular global monotone rank displacement
is not assumed or proved here.
\begin{theorem}[Bounded unrestricted takeover delay]\label{thm:delay}
For all sufficiently large $n$,
\[
 \boxed{0\le b_n-a_n<1.}
\]
\end{theorem}
\begin{proof}
The distinction between $a_n$ and $b_n$ matters here. At $a_n$ every complete rank has weight at most $N$, but a collection of elements selected from several ranks might still outweigh the atoms. We show that increasing the exponent by one removes even this possibility.

Take $\eta=1$ in the proof of Theorem~\ref{thm:jump}. At $a_n$, the combined weight of all nonatom rank levels outside the window $1<kL/n<3$ is exponentially small, and remains so for higher exponents. Within the window, $k<3n/L$ and hence, for sufficiently large $n$, $k\le n/4$. Lemma~\ref{lem:counts} therefore gives
\[
 s(P)\ge\frac{n(n-k)}{2k}\ge\frac{nL}{8}.
\]
If the exponent increases from $a_n$ to $a_n+1$, the weight of $P$ is multiplied by $s(P)^{-1}\le8/(nL)$. Each complete rank in the window had weight at most $N$ at $a_n$, so its new total weight is at most $8N/(nL)$. There are at most $n$ ranks in the window. Adding their weights and the exponentially small contribution outside the window gives
\[
 V_n(a_n+1)\le\frac{8N}{L}+o(1)<N
\]
for all sufficiently large $n$. Proposition~\ref{prop:charge} gives unique atomic optimality there among all antichains, not only among complete ranks. The inequality $V_n(a_n+1)<N$ is strict, and $V_n$ is continuous as a finite sum. It therefore holds at some exponent strictly smaller than $a_n+1$. By the definition of $b_n$, this proves $b_n<a_n+1$. The lower bound $a_n\le b_n$ was already established.
\end{proof}
\begin{remark}[Unrestricted competitors]
If $b_n>0$, there is an antichain distinct from the atomic level that ties with it at $b_n$, by Corollary~\ref{cor:threshold}. Since an antichain consisting only of atoms can have weight $N$ only if it contains every atom, the competing antichain must contain at least one partition of rank at least two. It must therefore omit at least one atom below such a partition. For any fixed $\eta>0$ and all sufficiently large $n$, it must contain a partition with $|kL/n-2|<\eta$. Otherwise, since $b_n\ge a_n$, the estimates in the proof of Theorem~\ref{thm:jump} would bound its entire weight from partitions of rank at least two by a quantity tending to zero. This could not compensate for even one omitted atom of weight one. This argument does not imply that the entire competing antichain is a full rank, or that its other partitions have similar block counts. No equality of the two thresholds is asserted.
\end{remark}
\subsection{The other terminal regime: positive signed exponents}
For completeness the positive branch also has a terminal single-rank regime, but it is the top rather than the atoms that dominates.
\begin{proposition}[Top takeover]\label{prop:top-takeover}
For each $n\ge2$, there is a finite $c_n\ge0$ such that the top partition is heaviest as a singleton exactly for $\beta\ge c_n$ on the branch $\beta\ge0$. It is uniquely heaviest for $\beta>c_n$. If $c_n>0$, a distinct antichain ties at $c_n$.
\end{proposition}
\begin{proof}
For $n=2$ there is only one partition of positive rank, which is the top partition, so take $c_n=0$. Suppose $n\ge3$. The top partition $\top$ has size $N$, and every other partition of positive rank has size strictly less than $N$. Because $\top$ is comparable with all elements, an antichain containing it can only be the singleton $\{\top\}$.

For any nonempty antichain $\mathcal A$ not containing $\top$, compare its weight with the weight $N^\beta$ of the top partition. The ratio is
\[
 \frac{w_\beta(\mathcal A)}{N^\beta}=\sum_{P\in\mathcal A}\left(\frac{s(P)}{N}\right)^\beta.
\]
Each base in the sum belongs to $(0,1)$, so the ratio is continuous, strictly decreasing in $\beta$, and tends to zero. The exponents for which this particular competitor has ratio at most one form a nonempty closed ray in $[0,\infty)$. Intersecting the finitely many such rays gives the exponents for which the top is optimal, with initial endpoint $c_n$. All the inequalities are strict beyond $c_n$. If $c_n>0$ and they were all strict at $c_n$, continuity would make them hold at a smaller exponent, contradicting minimality. Hence a distinct antichain ties at a positive endpoint.

For an explicit upper bound, there are $B_n-2$ partitions other than the finest and the top, and each has size at most $N-1$. The displayed ratio is thus bounded above by $(B_n-2)((N-1)/N)^\beta$. This is at most one once $\beta\ge\log(B_n-2)/\log(N/(N-1))$, as asserted.
\end{proof}
In contrast to the bounded-exponent transfer theorem, both terminal regimes involve exponent sequences that must escape any fixed compact interval as $n\to\infty$. No three-term expansion for $c_n$ is claimed.

\section{Rank displacement and cumulative cross-product inequalities}\label{sec:displacement}
\subsection{The rank-envelope problem}
Throughout this section, $n\ge2$ and ordinary rank indices are positive, $1\le j<n$. We study a different aspect of the rank envelope: how the maximizing ordinary ranks move as atomic size is penalized more strongly. Write $\tau\ge0$ for the inverse-power parameter, to distinguish it from the second size variable $t$ in cross products, and abbreviate $q_j(\tau)=q_{n,j}(\tau)$. Recall that $D_{n,j,s}$ counts the partitions of ordinary rank $j$ and atomic size $s$. For fixed $n,j$ and $\tau$, imagine sampling a partition from rank $j$ with probability proportional to its weight $s(P)^{-\tau}$. The resulting probability distribution of atomic size is the tilted rank-size law
\[
 p_{j,\tau}(s)=\frac{D_{n,j,s}s^{-\tau}}{q_j(\tau)},\qquad J_n(\tau)=\arg\max_j q_j(\tau).
\]
The denominator normalizes the probabilities to sum to one, and $J_n(\tau)$ is the set of all ranks maximizing the total weight, including any ties. To see the effect of the tilt, differentiate the finite sum $q_j(\tau)=\sum_s D_{n,j,s}\exp(-\tau\log s)$. Dividing its first derivative by $q_j$ gives
\[
 (\log q_j)'=-\E_{j,\tau}\log s.
\]
Dividing its second derivative by $q_j$ gives the expectation of $(\log s)^2$. Subtracting the square of the first logarithmic derivative therefore yields
\[
 (\log q_j)''=\Var_{j,\tau}(\log s).
\]
In other words, the relative rate at which a rank loses weight is the negative of its mean logarithmic atomic size under the tilted distribution. If higher ranks systematically have larger tilted sizes, they will lose weight faster than lower ranks. We make this idea precise below. The conjectured monotone rank displacement concerns the rank envelope, not unrestricted antichain optima.

For two ranks $i<j$, first-order stochastic dominance in the desired direction means that at every threshold $u$ the probability of a size at most $u$ is at least as large in the lower rank $i$ as in the higher rank $j$:
\begin{equation}\label{cdf}
 \sum_{s\le u}p_{i,\tau}(s)\ \ge\ \sum_{s\le u}p_{j,\tau}(s)
 \quad\text{for all }u.
\end{equation}
Write $A_s=D_{n,i,s}$ and $B_s=D_{n,j,s}$. These are the labelled multiplicities of size $s$ in the two ranks. We next eliminate the normalizing denominators in \eqref{cdf}. Define the unnormalized weight below the threshold in each rank by
\[
 L_i(u)=\sum_{s\le u} A_s s^{-\tau},\qquad L_j(u)=\sum_{s\le u} B_s s^{-\tau}.
\]
Since both rank totals are positive, \eqref{cdf} is equivalent to $L_i(u)q_j(\tau)-L_j(u)q_i(\tau)\ge0$. Write $q_i(\tau)=L_i(u)+R_i(u)$ and $q_j(\tau)=L_j(u)+R_j(u)$, where $R_i(u)$ and $R_j(u)$ are the weights strictly above the threshold in the respective ranks. The products involving both lower parts cancel, leaving $L_i(u)R_j(u)-L_j(u)R_i(u)\ge0$. Expanding these two products gives the equivalent inequality
\begin{equation}\label{cross}
 \sum_{s\le u<t}(A_sB_t-B_sA_t)(st)^{-\tau}\ge0.
\end{equation}
Each term is a difference of two products of multiplicities, multiplied by the positive weight $(st)^{-\tau}$. One might hope to show that every individual coefficient is nonnegative. This would be the likelihood-ratio ordering of the two rank-size distributions, namely $A_sB_t\ge B_sA_t$ for every $s<t$. But this stronger condition fails. At $n=7$, compare ranks $i=3$ and $j=4$. For sizes $s=5$ and $t=6$, the lower-rank multiplicities are $(0,35)$ and the higher-rank multiplicities are $(105,70)$. Their coefficient is
\[
 A_5 B_6-B_5 A_6=0\cdot70-105\cdot35=-3675.
\]
The full rows are
\[
\begin{array}{c|rrrrrrr}
 s&3&4&5&6&7&10\\\hline
 A_s&105&210&0&35&0&0\\
 B_s&0&0&105&70&105&21
\end{array}
\]
obtained directly from block-size multiplicities. Negative individual contributions are therefore unavoidable in a general argument. This does not imply failure of stochastic dominance: positive terms at other size pairs may compensate for the negative ones. The cumulative condition below exploits precisely this possibility.
\subsection{The cumulative cross-product condition}
\begin{conjecture}[CCP]\label{ccp}
For all $n\ge2$, $1\le i<n-1$, and real thresholds $u,v$, put $A_s=D_{n,i,s}$ and $B_s=D_{n,i+1,s}$. Then
\[
 C_{n,i,u}(v)=\sum_{\substack{s\le u<t\\st\le v}}(A_sB_t-B_sA_t)\ge0.
\]
\end{conjecture}
For fixed $u$, retain only pairs of sizes on opposite sides of the threshold, $s\le u<t$. Order their products $st$ from smallest to largest, and sum the coefficients $A_sB_t-B_sA_t$ in that order, grouping together all pairs with the same product. The CCP conjecture says that the cumulative sum is nonnegative at every such step. Individual summands may have either sign. Only integer thresholds need be checked, since the sizes and their products are integers and the cumulative sum changes only at these breakpoints. The conjecture is strictly less demanding on the tested rank pair at $n=7$ than the failed termwise condition.
\begin{theorem}[Product-prefix certificate]\label{prefix}
Fix adjacent positive ranks $i$ and $i+1$, with $1\le i\le n-2$, and a real threshold $u$. If $C_{n,i,u}(v)\ge0$ at every product threshold, then for every nonnegative nonincreasing function $g$ on the positive integers,
\[
 \sum_{s\le u<t}(A_sB_t-B_sA_t)g(st)\ge0.
\]
Conversely, validity for every such $g$ implies every product-prefix inequality.
\end{theorem}
\begin{proof}
For the fixed rank pair and threshold $u$, list the distinct products of the eligible size pairs as $p_1<\cdots<p_m$. If there are no eligible pairs, both inequalities are vacuous or zero. Otherwise put
\[
 c_\ell=\sum_{\substack{s\le u<t\\st=p_\ell}}(A_sB_t-B_sA_t),\qquad C_\ell=\sum_{h=1}^\ell c_h.
\]
The grouped coefficient $c_\ell$ accounts for all pairs at one product, whereas $C_\ell$ accounts for all pairs at that product or any earlier product. The hypothesis is precisely $C_\ell\ge0$ for every $\ell$. After grouping, the sum to be bounded is $\sum_{\ell=1}^m c_\ell g(p_\ell)$.

Set $C_0=0$ and use $c_\ell=C_\ell-C_{\ell-1}$. On substitution, the two sums telescope by shifting the index of the second sum. This is the discrete summation-by-parts identity
\[
 \sum_{\ell=1}^mc_\ell g(p_\ell)=C_mg(p_m)+\sum_{\ell=1}^{m-1}C_\ell\bigl(g(p_\ell)-g(p_{\ell+1})\bigr).
\]
Every $C_\ell$ is nonnegative by assumption. Every difference in parentheses is nonnegative because the $p_\ell$ increase and $g$ is nonincreasing; also $g(p_m)\ge0$. Hence the whole weighted sum is nonnegative, even though its individual coefficients $c_\ell$ may be negative.

Conversely, fix a product threshold $v$ and choose $g(p)=\mathbf1_{\{p\le v\}}$. This is a nonnegative nonincreasing function, and the weighted sum is exactly the product-prefix sum $C_{n,i,u}(v)$. Its assumed nonnegativity proves the converse. If one requires strictly positive $g$, add a constant $\epsilon>0$ to this indicator and let $\epsilon\downarrow0$, using finiteness of the sum.
\end{proof}
\begin{remark}
The converse concerns all product kernels, not just inverse-power kernels. A product kernel $g(st)$ need not factor as a common weight on the two sizes. Consequently, the theorem does not establish stochastic dominance under an arbitrary positive decreasing tilt $h(s)$: that would involve $h(s)h(t)$, which need not be a function of $st$.
\end{remark}
\begin{corollary}
CCP implies \eqref{cdf} for every adjacent rank pair and every real $\tau\ge0$. By transitivity of the CDF inequalities, it then holds for all rank pairs.
\end{corollary}
\begin{proof}
For every $\tau\ge0$, the function $g(p)=p^{-\tau}$ is positive and nonincreasing. Theorem~\ref{prefix} thus gives \eqref{cross} for each adjacent pair of ranks. This is equivalent to \eqref{cdf} by the preceding calculation. For fixed $\tau$ and $u$, the inequalities for successive ranks can be chained from any rank $i$ to a higher rank $j$, proving the same comparison for all pairs.
\end{proof}
\subsection{From dominance to strong displacement}
\begin{theorem}
Suppose \eqref{cdf} holds for all adjacent rank pairs and all $\tau\ge0$. Then for every $i<j$, $q_j(\tau)/q_i(\tau)$ is strictly decreasing on $[0,\infty)$. In particular, if $\tau_1<\tau_2$, then
\[
 \max J_n(\tau_2)\le\min J_n(\tau_1).
\]
\end{theorem}
\begin{proof}
Fix ranks $i<j$. By transitivity, the assumed stochastic dominance for adjacent ranks gives \eqref{cdf} for this pair at all $\tau\ge0$. This means that the tilted size in rank $j$ lies above any given threshold with at least as much probability as in rank $i$. To make the implication for logarithmic means explicit, write the expectation of a function of size using the common ordered support $s_1<\cdots<s_m$ of the two distributions. For either distribution,
\[
 \E\log s=\log s_1+\sum_{l=1}^{m-1}(\log s_{l+1}-\log s_l)\Pr(s>s_l).
\]
Indeed, the sum telescopes to $\log s$ for every attained size before taking expectations. The differences of logarithms are nonnegative. The larger upper-tail probabilities in rank $j$ therefore give $\E_{i,\tau}\log s\le\E_{j,\tau}\log s$. The logarithmic derivatives established above imply
\[
 \frac{d}{d\tau}\log\frac{q_j(\tau)}{q_i(\tau)}=\E_{i,\tau}\log s-\E_{j,\tau}\log s\le0.
\]
Thus the ratio is nonincreasing. We still need strict decrease, which cannot be inferred merely from a nonpositive derivative.

The minimum size at rank $j$ is strictly increasing with $j$: split a nonsingleton block of any size-minimizing partition in rank $j$ into two nonempty blocks. This decreases the rank by one and the atomic size by the positive product of the two new block sizes. Consequently the minimum at rank $j-1$ is strictly smaller than the minimum at rank $j$. For any $i<j$, bounding the numerator by the number of partitions in rank $j$ times its maximum individual weight, and retaining one minimum-size partition in the denominator, yields
\[
 0<\frac{q_j(\tau)}{q_i(\tau)}\le S(n,n-j)\left(\frac{s_{\min}(n,i)}{s_{\min}(n,j)}\right)^\tau.
\]
The base is strictly less than one, so the ratio tends to zero as $\tau\to\infty$. Since the ratio is positive and real analytic (the denominator is a positive exponential sum), a nonincreasing ratio which took the same value at two distinct exponents would be constant throughout the interval between them, hence everywhere by the identity theorem for real-analytic functions. This would contradict its positive values and its zero limit. Thus the ratio is strictly decreasing.

Finally fix $\tau_1<\tau_2$ and let $i\in J_n(\tau_1)$. Suppose for contradiction that $j>i$ belongs to $J_n(\tau_2)$. At $\tau_1$ the maximality of rank $i$ gives $q_j(\tau_1)/q_i(\tau_1)\le1$. Strict decrease then gives $q_j(\tau_2)/q_i(\tau_2)<1$, contradicting the maximality of rank $j$ at $\tau_2$. Thus every maximizing rank at the later exponent is at most every maximizing rank at the earlier exponent, including when either exponent has ties. This is the stated strong displacement inequality.
\end{proof}
Thus CCP provides the implication chain
\[
\begin{gathered}
 \text{CCP}\ \Longrightarrow\ \text{tilted stochastic dominance}\\
 \Longrightarrow\ \text{strict ratio monotonicity}\ \Longrightarrow\ \text{strict no-return}\\
 \Longrightarrow\ \text{strong monotone rank displacement}.
\end{gathered}
\]
No reverse implication is claimed. None of these statements alone proves $H_n(-\tau)=\max_jq_j(\tau)$ for unrestricted antichains.
\subsection{Finite exact verification and limitations}
The coefficient recurrence \eqref{eq:count-rec} generates the rank-size rows with arbitrary-precision integers. For a fixed adjacent rank pair, let $s_1<\cdots<s_m$ be the union of the sizes attained in either rank. A threshold $u$ between $s_q$ and $s_{q+1}$ selects precisely those pairs $s_l,s_r$ for which $l\le q<r$. The coefficient $A_{s_l}B_{s_r}-B_{s_l}A_{s_r}$ must therefore be added to the cumulative sum for every such threshold index $q$, at the moment when the product cutoff $v$ reaches $s_ls_r$. Initially every cumulative sum is zero. Process the distinct products in increasing order and, for each product, add all its coefficients to the appropriate cumulative sums before checking nonnegativity. Grouping tied products is essential, since a single product cutoff includes all pairs at that product simultaneously, not just some of them. This covers all real thresholds $u,v$, because the cumulative sums are constant between successive size and product breakpoints. An exact Python implementation of this procedure was replayed through $n=35$, passing all 561 adjacent-rank instances. It uses exact integer arithmetic, with no numerical tolerance. This is a replay of the existing implementation, not a second independently implemented proof. Universal CCP and universal strong rank displacement remain conjectures. No unrestricted-flow or continuous-envelope computational claim is made here.

One possible analytical approach is suggested directly by the coefficient $A_sB_t-B_sA_t$ for $s<t$. The first product counts choices of a size-$s$ partition in the lower rank and a size-$t$ partition in the higher rank. The second counts choices in the opposite arrangement of sizes. A negative coefficient signifies an excess of choices of the second kind. One might seek to cancel these excesses by matching them to choices contributing positively, while respecting the threshold $s\le u<t$ and ensuring that the compensating positive contribution occurs at a product no larger than the negative one. Such a matching of pairs is distinct from a coupling of individual partitions supported on refinement relations: no graph of comparable partitions is required by CCP itself. When the two size supports are ordered without overlap, the termwise condition holds; overlap and gaps in the supports present the genuine difficulty. This is a possible approach, not a proof of CCP. Failure of CCP would not by itself refute tilted stochastic dominance or rank displacement.

\section{Restoration thresholds and signed critical exponents}\label{sec:thresholds}
\subsection{Restoration and optional bending}
The atomic takeover exponents of Section~\ref{sec:takeover} compare the atomic level specifically with other ranks or antichains. We now ask a different question: at what inverse-power exponent does \emph{some} complete rank become optimal among all antichains? Since equality of the optimal values might be lost again at a larger exponent, we distinguish its first occurrence from its permanent restoration. For $n\ge2$ define the first and permanent inverse-power restoration exponents
\begin{align*}
 t_{\rm first}(n)&=\min\{t\ge0:H_n(-t)=R_n(-t)\},\\
 t_{\rm perm}(n)&=\min\{t\ge0:H_n(-u)=R_n(-u)\ \text{for all }u\ge t\}.
\end{align*}
Both minima exist. Indeed $H_n(-t)$ and $R_n(-t)$ are continuous in $t$, since each is the maximum of finitely many continuous weight functions. Their equality set is closed and nonempty: it contains the ray $[b_n,\infty)$ by Corollary~\ref{cor:threshold}. Hence it has a smallest nonnegative element, $t_{\rm first}(n)$. The set of permanent restoration exponents is also nonempty. To see that it is closed, let a sequence of such exponents converge to $t$. For any $u>t$, a sufficiently late member of the sequence is smaller than $u$, so equality holds at $u$ by the definition of permanent restoration. Continuity gives equality at $t$ as well. Thus $t$ itself is a permanent restoration exponent. We have
\[
 0\le t_{\rm first}(n)\le t_{\rm perm}(n)\le b_n,
 \qquad t_{\rm first}(n)=0\iff W_n=M_n.
\]
The inequalities follow from the definitions and the inclusion of the atomic takeover ray in the equality set. The equivalence at zero uses $H_n(0)=W_n$ and $R_n(0)=M_n$. By Theorem~\ref{thm:transfer} and Corollary~\ref{cor:weighted-asymptotic}, weighted Sperner equality fails throughout every fixed bounded interval of inverse-power exponents once $n$ is sufficiently large. Hence $t_{\rm first}(n)\to\infty$. The upper bound $t_{\rm perm}(n)\le b_n$ and Theorem~\ref{thm:take} supply an upper bound of order $n$ for both thresholds; neither result locates the first restoration in the intervening regime. Equality of the two restoration exponents is not assumed. Similarly top takeover implies eventual weighted Sperner equality on the positive branch but need not be the first restoration there.

For $n\ge4$ let $\mathcal M_n$ denote the class of antichains having elements in at least two ordinary ranks, which we call mixed-rank antichains. This class is nonempty: the partitions $12|34$ and $13|2|4$, with all remaining labels singleton, have ranks two and one respectively. They are incomparable, since the pair $13$ lies together in the rank-one partition but not in the rank-two partition, and the reverse refinement is impossible by rank. For $n\le3$ no mixed-rank antichains exist, as any distinct positive ranks then consist of atoms and the top, which is comparable to all atoms. Define for signed $\beta$
\[
 G_n(\beta)=\max_{\mathcal A\in\mathcal M_n}w_\beta(\mathcal A),
 \qquad \Gamma_n(\beta)=R_n(\beta)-G_n(\beta).
\]
The quantity $G_n(\beta)$ is the largest weight among mixed-rank antichains, whereas $R_n(\beta)$ is the largest weight among complete ranks. Every antichain is either mixed-rank or contained in a single rank. In the latter case its weight is at most the weight of the complete rank, with equality only if it is that full rank, since all weights on $\Pi_n^+$ are positive. Therefore
\[
 H_n(\beta)=\max(R_n(\beta),G_n(\beta)),\qquad \Delta_n(\beta)=(-\Gamma_n(\beta))_+.
\]
If $\Gamma_n(\beta)>0$, only complete ranks can be optimal (complete rank rigidity). If $\Gamma_n(\beta)=0$, a complete rank and a mixed-rank antichain are both optimal (optional bending). If $\Gamma_n(\beta)<0$, every optimum occupies more than one rank (necessary bending). The equation $\Gamma_n(\beta)=0$ need not have a unique root. The root defined below instead has a fixed unweighted benchmark.

\subsection{A fixed-benchmark signed exponent}
Let $n^*=\min\{n\ge2:W_n>M_n\}$ be the ordinary Canfield number.
\begin{theorem}[Existence, uniqueness and sign]\label{signed}
For every $n\ge4$ there is a unique real number $\theta_n$ such that
\[
 \boxed{F_n(\theta_n)=M_n,\qquad
 F_n(\theta)=\max_{\mathcal A\in\mathcal M_n}\sum_{P\in\mathcal A}s(P)^\theta.}
\]
It satisfies
\[
\begin{array}{rcl}
 \theta_n>0&\Longleftrightarrow&G_n(0)<M_n,\\
 \theta_n=0&\Longleftrightarrow&G_n(0)=M_n,\\
 \theta_n<0&\Longleftrightarrow&G_n(0)>M_n.
\end{array}
\]
In particular $n^*=\min\{n\ge4:\theta_n<0\}$.
\end{theorem}
\begin{proof}
For a fixed mixed-rank antichain $\mathcal A$, write its power sum as
\[
 f_{\mathcal A}(\theta)=\sum_{P\in\mathcal A}s(P)^\theta.
\]
This is a continuous function of $\theta$. All atoms have rank one, so $\mathcal A$ must contain at least one partition of rank at least two and, consequently, of size at least two. The corresponding summand is strictly increasing in $\theta$; the remaining summands are nondecreasing. Hence every such power sum is strictly increasing. Their maximum $F_n$ is continuous because the class of antichains is finite. It is also strictly increasing: for $x<y$, choose an antichain attaining the maximum at $x$. Then
\[
 F_n(y)\ge f_{\mathcal A}(y)>f_{\mathcal A}(x)=F_n(x).
\]

As $\theta\to+\infty$ the power sum of any mixed-rank antichain tends to infinity, because of a summand of size at least two. In the opposite limit, $\theta\to-\infty$, all summands of sizes greater than one vanish, whereas the weight of every atom remains one. Every mixed-rank antichain contains a partition of rank at least two, so it cannot contain any atom below this partition. Thus it omits at least one of the $N$ atoms and its limiting weight is at most $N-1$. As the maximum is over a finite class, its limit is the maximum of the individual limits. Since $M_n\ge N$, we conclude that
\[
 \lim_{\theta\to-\infty}F_n(\theta)\le N-1<M_n,\qquad \lim_{\theta\to+\infty}F_n(\theta)=+\infty.
\]
By continuity and strict increase, $F_n$ crosses the fixed positive benchmark $M_n$ at exactly one real exponent $\theta_n$. Its location relative to zero is determined by $F_n(0)=G_n(0)$: the crossing lies to the right of zero, at zero, or to the left of zero as $G_n(0)$ is smaller than, equal to, or larger than $M_n$. This gives the three sign equivalences.

At zero the weights are ordinary cardinalities. Every maximal cardinality antichain is either in a single rank or mixed-rank, so $W_n=\max(M_n,G_n(0))$. In particular $W_n>M_n$ is equivalent to $G_n(0)>M_n$, and thus to $\theta_n<0$. Since $\Pi_n$ is Sperner for $n\le3$ by inspection, taking the first such $n$ proves the formula for $n^*$.
\end{proof}
Here $\theta_n$ is measured in the signed power convention of \eqref{eq:power}. The fixed benchmark is the unweighted cardinality $M_n$, not the maximum ordinary-rank weight at that exponent. The latter varies with the exponent, and the argument would not establish uniqueness for it.

Thus strict positivity holds below $n^*$ only if there are no mixed-rank ties there; zero identifies a tie, not the first strict failure. The first strict failure already has $\theta_{n^*}<0$. Universal negativity thereafter would require a separate persistence theorem. The signed invariant realizes the desired transition without imposing an unjustified equality at an integer breakpoint.
\subsection{Elementary quantitative bounds}
For any $\mathcal A\in\mathcal M_n$, let $a$ be its number of atoms and $q=|\mathcal A|-a\ge1$ its number of partitions of rank at least two. Consider the power sum of this one antichain as a function of $\theta$. Its limit at $-\infty$ is $a<M_n$, its limit at $+\infty$ is infinity, and it increases strictly. There is therefore a unique real $\theta(\mathcal A)$ solving
\[
 \sum_{P\in\mathcal A}s(P)^{\theta(\mathcal A)}=M_n.
\]
In fact
\[
 \boxed{\theta_n=\min_{\mathcal A\in\mathcal M_n}\theta(\mathcal A).}
\]
Indeed, before the first individual crossing all power sums are strictly below $M_n$; at the earliest crossing at least one reaches $M_n$ and none exceeds it. Their maximum therefore reaches $M_n$ there for the first time, proving the displayed identity.

To bound an individual crossing without knowing the entire size distribution, subtract the constant weight $a$ of its atoms and divide by $q$. Put $z=(M_n-a)/q>0$. At $\theta=\theta(\mathcal A)$ this gives
\[
 z=\frac1q\sum_{\substack{P\in\mathcal A\\r(P)\ge2}} s(P)^\theta.
\]
Thus $z$ is the arithmetic mean of the power weights of the $q$ remaining partitions. Each of their sizes lies in $[2,N]$. At $\theta=0$ this mean is one, and it is strictly increasing in $\theta$, so the sign of the individual crossing is the sign of $z-1$. If $z\ge1$, then $\theta\ge0$ and the mean is between $2^\theta$ and $N^\theta$. Taking logarithms gives
\[
 \frac{\log z}{\log N}\le\theta(\mathcal A)\le\frac{\log z}{\log2};
\]
If $z\le1$, then $\theta\le0$ and the power function is nonincreasing on $[2,N]$. The mean is now between $N^\theta$ and $2^\theta$, giving the reversed bounds
\[
 \frac{\log z}{\log2}\le\theta(\mathcal A)\le\frac{\log z}{\log N}.
\]
At $z=1$ both bounds give zero. In particular any explicit mixed-rank antichain gives an upper bound on $\theta_n$, even if its exact size profile is unknown: use the upper bound on its own crossing and then the minimum characterization of $\theta_n$.

There is also a simple lower certificate for strict Sperner behavior. Suppose a verified upper bound on the cardinality of every mixed-rank antichain is $m<M_n$, that is, $G_n(0)\le m<M_n$. The sign theorem then gives $\theta_n>0$. For $\theta\ge0$, each of at most $m$ summands has weight at most $N^\theta$. Thus $F_n(\theta)\le mN^\theta$. Evaluating at the crossing gives $M_n\le mN^{\theta_n}$, or
\[
 \theta_n\ge\frac{\log(M_n/m)}{\log N}.
\]
This is an upper-bound problem on mixed-rank cardinalities, not a consequence of a lower-bound construction.
\subsection{Open questions}
The function $C(\beta)$ generalizes the first strict failure of the Sperner property, with $C(0)=n^*$. Its finiteness at each fixed exponent follows from Corollary~\ref{cor:weighted-asymptotic}. No monotonicity of $C(\beta)$, persistence of failure in the integer index $n$, or ordering of the first inverse-size failure relative to $n^*$ is implied. The signed root $\theta_n$ reformulates the ordinary Canfield problem but does not bypass optimization over mixed-rank antichains. A constructive mixed-rank witness of weight greater than $M_n$ in the unweighted case gives a negative upper certificate for $\theta_n$; a failed witness does not give a lower certificate for the width.

Several further questions now concern the parametric geometry itself. Can one determine the first and permanent restoration exponents, and can these differ? Is the eventual gap $b_n-a_n$ identically zero for some range of $n$, or does unrestricted bending survive after the rank-envelope takeover? Does the universal dispersion bound have the correct exponent for heaviest partition antichains, or can local compression arguments yield sharper bounds for weighted interfaces? How do the minimum and maximum weighted variances behave when heaviest antichains change as the exponent varies? The two-parameter deformation offers a way to separate the rank penalty from the relative redundancy penalty. 

\section{Conclusions and scope}
Atomic size links the combinatorics of block profiles with the weighted extremal problem. Exact orbit reduction and rank-conditioned enumeration retain labelled multiplicities, whereas atomic join redundancy separates rank from size. The bounded-exponent transfer theorem shows that weighting by any fixed power of size cannot eliminate eventual necessary bending. The inverse branch nevertheless has an eventual atomic regime at exponents of order $n$, with a sharply localized final rank transition and an unrestricted delay bounded by one. The positive branch has a terminal top regime. Between these regimes lies the unresolved phase structure of weighted Sperner equality and weighted bending. The finite CCP replay is a certificate for the stated range only. Universal displacement, restoration and precise weighted dispersion remain separate questions. The manuscript does not claim a new ordinary Canfield bound or bibliographical priority for classical ingredients.

\paragraph{Computational reproducibility.} The preprint and Computational Supplement v1.0 are available at \texttt{https://doi.org/10.5281/zenodo.25563395}. The supplement reproduces the exact check in Section~8.4 and verifies it independently by enumerating block types.

\paragraph{Acknowledgments.} The author used ChatGPT (OpenAI) as a mathematical interlocutor in the exploration, development and critical examination of candidate proofs, computation and writing. Codex contributed implementation scripts, exact computational certificates and selected finite proof steps in the wider research project. The exposition deliberately emphasizes human readability, with analytical proofs intended to be understood and assessed independently of any AI system or automated proof assistant. The author has sought to make the mathematical development not only accessible and rigorous, but also intellectually engaging and enjoyable to read. The author retains responsibility for the research direction, the selection and verification of results and any errors. The internal proof reviews are not independent human peer review.


\begin{thebibliography}{99}
\bibitem{Aigner1997} M. Aigner, \emph{Combinatorial Theory}, Classics in Mathematics, Springer-Verlag, Berlin, 1997 (reprint of the 1979 edition).
\bibitem{Bollobas1965} B. Bollob\'as, On generalized graphs, \emph{Acta Math. Acad. Sci. Hungar.} 16 (1965), 447--452. DOI: 10.1007/BF01904851.
\bibitem{Bona2006} M. B\'ona, \emph{A Walk Through Combinatorics: An Introduction to Enumeration and Graph Theory}, 2nd ed., World Scientific, 2006.
\bibitem{C78} E. R. Canfield, On a problem of Rota, \emph{Adv. Math.} 29 (1978), 1--10.
\bibitem{C98} E. R. Canfield, The size of the largest antichain in the partition lattice, \emph{J. Combin. Theory Ser. A} 83 (1998), 188--201. DOI: 10.1006/jcta.1998.2871.
\bibitem{CH} E. R. Canfield and L. H. Harper, Large antichains in the partition lattice, \emph{Random Structures \& Algorithms} 6 (1995), 89--104. DOI: 10.1002/rsa.3240060109.
\bibitem{Engel} K. Engel, \emph{Sperner Theory}, Cambridge University Press, 1997.
\bibitem{FS2009} P. Flajolet and R. Sedgewick, \emph{Analytic Combinatorics}, Cambridge University Press, 2009.
\bibitem{GKP} R. L. Graham, D. E. Knuth and O. Patashnik, \emph{Concrete Mathematics: A Foundation for Computer Science}, 2nd ed., Addison-Wesley, 1994.
\bibitem{GW1989} M. Gr\"otschel and Y. Wakabayashi, A cutting plane algorithm for a clustering problem, \emph{Math. Program.} 45 (1989), 59--96.
\bibitem{GW1990} M. Gr\"otschel and Y. Wakabayashi, Facets of the clique partitioning polytope, \emph{Math. Program.} 47 (1990), 367--387.
\bibitem{GS} J. Grunwald and G. Serafin, Explicit bounds for Bell numbers and their ratios, arXiv:2408.14182 [math.NT] (2024).
\bibitem{Harper} L. H. Harper, Stirling behavior is asymptotically normal, \emph{Ann. Math. Statist.} 38 (1967), 410--414.
\bibitem{KEL1971} D. Kleitman, M. Edelberg and D. Lubell, Maximal sized antichains in partial orders, \emph{Discrete Math.} 1 (1971), 47--53. DOI: 10.1016/0012-365X(71)90006-9.
\bibitem{Lubell1966} D. Lubell, A short proof of Sperner's lemma, \emph{J. Combin. Theory} 1 (1966), 299. DOI: 10.1016/S0021-9800(66)80035-2.
\bibitem{Meshalkin1963} L. D. Meshalkin, Generalization of Sperner's theorem on the number of subsets of a finite set, \emph{Theory Probab. Appl.} 8 (1963), 203--204. DOI: 10.1137/1108023.
\bibitem{OEISA001187} OEIS Foundation Inc. (2026), Number of connected labeled graphs with n nodes, Entry A001187 in \emph{The On-Line Encyclopedia of Integer Sequences}, \texttt{https://oeis.org/A001187}.
\bibitem{Rossi2011} G. Rossi, \emph{Partition distances}, arXiv:1106.4579 [cs.DM] (2011).
\bibitem{Rossi2015} G. Rossi, \emph{Weighted paths between partitions}, arXiv:1509.01852 [cs.DM] (2015; revised 2016).
\bibitem{Sperner1928} E. Sperner, Ein Satz \"uber Untermengen einer endlichen Menge, \emph{Math. Z.} 27 (1928), 544--548.
\bibitem{Stanley1986} R. P. Stanley, Two poset polytopes, \emph{Discrete Comput. Geom.} 1 (1986), 9--23.
\bibitem{Yamamoto1954} K. Yamamoto, Logarithmic order of free distributive lattice, \emph{J. Math. Soc. Japan} 6 (1954), 343--353. DOI: 10.2969/jmsj/00630343.
\end{thebibliography}
\end{document}